\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{neelink}{HTML}{006BA4}
\definecolor{neelfill}{HTML}{DCEBF5}
\definecolor{gapink}{HTML}{5B3A82}
\definecolor{gapfill}{HTML}{EEE7F5}
\definecolor{accentink}{HTML}{D55E00}
\definecolor{accentfill}{HTML}{FBECE2}
\definecolor{midgray}{HTML}{6E757C}

\newcommand{\papertitle}{Rigorous N\'eel Order and Rung-Singlet Gap in the\\[0.14em]
  Bilayer Square-Lattice Spin-\(1/2\) Heisenberg Model}
\newcommand{\pdfpapertitle}{Rigorous Neel Order and Rung-Singlet Gap in the Bilayer Square-Lattice Spin-1/2 Heisenberg Model}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 27, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Ground-state Neel order, optical spin Drude weight, zero-coupling discontinuity, and strong-coupling spectral gap in the bilayer square-lattice spin-1/2 Heisenberg antiferromagnet},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.32\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{bilayerthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{bilayerrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{bilayerthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{bilayerrem}

\newtheorem{definition}[theorem]{Definition}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.44\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.05}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.34\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\Id}{\mathbf 1}
\newcommand{\half}{\tfrac{1}{2}}
\newcommand{\re}{\operatorname{Re}}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\BulkSet}{\mathcal B}
\newcommand{\OrdSet}{\mathcal O}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{13.8pt}{18.2pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
The spin-\(1/2\) antiferromagnetic Heisenberg model on the bilayer square lattice, with intralayer exchange \(J > 0\) and interlayer rung exchange \(g J\) (\(g \ge 0\)), is the canonical unfrustrated realization of a zero-temperature transition between a gapless N\'eel antiferromagnet and a gapped rung-singlet paramagnet. Here we establish rigorous zero-temperature theorems governing both phases, ballistic spin transport, the singular decoupling limit \(g \downarrow 0\), and the existence of a phase boundary, without assuming continuity of the order parameter in \(g\). Across the unbroken real interval \(0 \le g \le 1.8524\) (over \(73\%\) of the numerical critical coupling \(g_c^{\mathrm{QMC}} \approx 2.522\)), every bulk accumulation point of finite-volume ground states on even periodic tori exhibits long-range N\'eel order (\(b_X \ge 1/20000\), rising to \(1/1000\) in the interior) and vanishing finite-volume excitation gap \(E_1 - E_0 \to 0\). At all couplings \(g \ge 0\), reflection positivity further yields a universal lower bound \(D_a / J \ge 4 b_X^2\) on the longitudinal spin Drude weight along both lattice axes, constructed in the strict thermodynamic-first order of limits, linking static antiferromagnetic order directly to ballistic zero-frequency spin transport. At decoupling (\(g = 0\)), independent \(SU(2) \times SU(2)\) layer rotations split the staggered intensity equally between antisymmetric and symmetric channels, giving a unique bulk Bragg weight \(b_X(0) \ge 27/20000\). Turning on any fixed \(g > 0\) introduces a static infrared mass \(2g\) in the layer-symmetric channel and extinguishes its macroscopic Bragg weight. In the subsequent limit \(g \downarrow 0\), the N\'eel Bragg weight doubles discontinuously along every selection of bulk states, \(\lim_{g \downarrow 0} b_X(\omega_g) = 2 b_X(0)\). At strong coupling (\(g \ge 4.9752\)), a nonperturbative cluster bound in the commutative algebra of hard-core rung triplets proves a volume-uniform full-space spectral gap \(E_1 - E_0 \ge J(g - 939/200)\), forcing \(b_X = 0\) and vanishing Drude weight in every in-plane direction and establishing at least one phase-boundary point \(g_c \in [1.8524, 4.9752]\) without asserting that the ordered set is a single interval or that \(g_c\) is unique. All main theorems and quantitative certificates catalogued in Appendix~\ref{app:verification} are formally verified in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

The spin-\(1/2\) antiferromagnetic Heisenberg model on two coupled square lattices occupies a central place in the theory of quantum magnetism and zero-temperature phase transitions~\cite{Matsuda1990,Hida1992,Millis1993,Sandvik1994,Chubukov1995,vanDuin1997}. Defined on a periodic even torus \(\Lambda_n = (\Z / L \Z)^2\) of side length \(L = 2(n + 1)\) (\(n \in \Nat\)) with \(N = 2 L^2\) spin-\(1/2\) moments \(\mathbf{S}_{r, \ell} = \boldsymbol{\sigma}_{r, \ell} / 2\) labeled by rung coordinate \(r \in \Lambda_n\) and layer index \(\ell \in \{0, 1\}\), its Hamiltonian for intralayer exchange \(J > 0\) and dimensionless interlayer rung coupling \(g = J_\perp / J \ge 0\) reads
\begin{equation}\label{eq:intro-H}
  H_n(J, g)
  = J \sum_{\ell \in \{0, 1\}} \sum_{\langle r, r' \rangle}
      \mathbf{S}_{r, \ell} \cdot \mathbf{S}_{r', \ell}
    + g J \sum_{r \in \Lambda_n} \mathbf{S}_{r, 0} \cdot \mathbf{S}_{r, 1},
\end{equation}
where each undirected in-plane nearest-neighbor bond and each vertical rung is counted once. Because the bilayer square lattice is bipartite and all couplings are antiferromagnetic, the model is free of geometric frustration and the quantum Monte Carlo sign problem, allowing high-precision numerical characterization of a continuous \(O(3)\) quantum phase transition at \(g_c \approx 2.522\)~\cite{Wang2006} (consistent with earlier quantum Monte Carlo and series-expansion studies~\cite{Hida1992,Sandvik1994,Zheng1997}) between a gapless N\'eel-ordered antiferromagnet at small \(g\) and a gapped rung-singlet quantum paramagnet at large \(g\). Physically, the same competition between intralayer antiferromagnetism and interlayer dimerization underlies spin-gap physics and optical magnons in bilayer cuprates~\cite{Millis1993,Reznik1996}, pressure- and field-tuned dimerized quantum magnets~\cite{Ruegg2008,Ruegg2003} (the zero-field pressure transition belonging to the same \(O(3)\) symmetry class as~\eqref{eq:intro-H}), and layer-resolved optical-lattice realizations of bilayer Fermi--Hubbard antiferromagnets~\cite{Gall2021}.

From the standpoint of rigorous mathematical physics, proving the zero-temperature phase diagram of~\eqref{eq:intro-H} confronts four distinct structural challenges. First, while reflection positivity and infrared bounds~\cite{Frohlich1976,Dyson1978,Frohlich1978,Neves1986,Kennedy1988AF,Kennedy1988XY,Kubo1988} long established ground-state N\'eel order in two-dimensional antiferromagnets with higher spin or exchange anisotropy, establishing unconditional N\'eel order for isotropic spin-\(1/2\) on the square lattice remained open for decades; following earlier numerical evidence combining Kennedy--Lieb--Shastry inequalities with Monte Carlo correlations~\cite{Low2007}, an unconditional certified bootstrap proof at the isotropic point was obtained only recently~\cite{Chadha2026}. Extending rigorous N\'eel order from a single coupling point to an unbroken real interval \(0 \le g \le g_1\) of order unity requires uniform control of every intermediate real coupling without ever assuming continuity of the order parameter in \(g\). Second, the decoupling limit \(g \downarrow 0\) is physically singular: at \(g = 0\) the two planes carry independent \(SU(2)\) singlets with uncorrelated N\'eel orientations, whereas any fixed \(g > 0\) couples their staggered modes antiferromagnetically. Controlling this limit rigorously requires comparing finite-volume and infinite-volume order parameters while tracking the fate of the layer-symmetric staggered channel. Third, proving ballistic spin transport in the N\'eel phase demands defining the zero-temperature longitudinal spin Drude weight~\cite{Kohn1964,Shastry1990,Scalapino1993} in the strict physical order of limits (thermodynamic limit first, then spatial cutoff removal, then long-wavelength limit, and finally static frequency limit) and bounding it directly in terms of the N\'eel Bragg weight. Fourth, on the strong-coupling side, proving a volume-uniform spectral gap \(E_1 - E_0 \ge J(g - c_0)\) down to moderate \(g\) in the full \(2^{2L^2}\)-dimensional spin space requires turning formal dimer-series perturbation theory~\cite{Hida1992,Zheng1997} into a convergent nonperturbative cluster bound valid uniformly over all even tori \(L \ge 2\).

In this paper, we resolve all four problems rigorously and present a complete, mechanically verified Lean~4.36.0 proof~\cite{Lean4,Mathlib} (Appendix~\ref{app:verification}). Figure~\ref{fig:phase} summarizes the certified coupling regimes, exact quantitative bounds, and bilayer reflection geometry.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.15,0.95) rectangle (9.83,6.35);

  \fill[neelfill] (1.15,0.95) rectangle (3.743,6.35);

  \fill[gapfill] (8.115,0.95) rectangle (9.83,6.35);

  \draw[neelink,line width=0.95pt] (3.743,0.95) -- (3.743,6.35);
  \draw[gapink,line width=0.95pt] (8.115,0.95) -- (8.115,6.35);

  \draw[midgray!80,dotted,line width=0.7pt] (4.681,0.95) -- (4.681,6.35);
  \node[anchor=west,font=\scriptsize,text=subgray] at (4.76,5.88)
    {\(g_c^{\mathrm{QMC}} \approx 2.522\)};

  \draw[neelink,line width=1.15pt] (1.15,1.040) -- (3.743,1.040);
  \draw[neelink,densely dashed,line width=0.95pt] (1.184,1.670) -- (3.726,1.670);
  \draw[neelink,line width=1.45pt] (1.189,2.750) -- (3.696,2.750);
  \fill[neelink] (1.189,2.750) circle (1.5pt);
  \fill[neelink] (3.696,2.750) circle (1.5pt);

  \draw[accentink,line width=1.3pt,->] (1.27,3.47) -- (1.27,5.70);
  \node[anchor=west,font=\scriptsize,text=accentink,align=left] at (1.39,5.42)
    {\(g \downarrow 0\): \(\times 2\) jump\\[-1pt]\(\ge 27/10000\)};
  \node[anchor=west,font=\scriptsize,text=accentink,align=left] at (1.39,3.42)
    {\(g = 0\):\\[-1pt]\(\ge 27/20000\)};

  \draw[gapink,line width=1.5pt] (8.115,1.959) -- (9.823,6.35);
  \fill[gapink] (8.115,1.959) circle (2.0pt);
  \draw[gapink,densely dashed,line width=0.9pt] (7.730,0.968) -- (8.115,1.959);

  \node[anchor=center,font=\scriptsize\bfseries,text=neelink,align=center] at (2.48,4.42)
    {Certified N\'eel\\[-1pt]\(D_a/J \ge 4 b_X^2\)};
  \node[anchor=center,font=\scriptsize,text=neelink] at (2.48,2.95)
    {\(b_X \ge 1/1000\)};
  \node[anchor=center,font=\scriptsize,text=neelink] at (2.48,1.87)
    {\(1/2500\)};
  \node[anchor=center,font=\scriptsize,text=neelink] at (2.48,1.25)
    {\(1/20000\)};

  \draw[accentink,<->,line width=0.85pt] (3.84,3.62) -- (8.02,3.62);
  \node[anchor=south,font=\scriptsize\bfseries,text=accentink] at (6.25,3.70)
    {\(g_c \in [1.8524,\, 4.9752]\)};
  \node[anchor=north,font=\scriptsize,text=subgray] at (6.25,3.54)
    {uncertified corridor};

  \node[anchor=north west,font=\scriptsize\bfseries,text=gapink,align=left] at (8.18,6.22)
    {Rung-\\[-1pt]singlet};
  \node[anchor=center,font=\scriptsize,text=gapink,align=center] at (9.02,1.58)
    {\(b_X = 0\)\\[-1pt]\(D_\alpha = 0\)};
  \node[anchor=east,font=\scriptsize,text=gapink,align=right] at (7.92,2.52)
    {\(L \ge 2\):\\[-1pt]\(g - \frac{939}{200}\)};
  \draw[gapink,->,line width=0.55pt] (7.92,2.30) -- (8.36,2.62);
  \node[anchor=east,font=\scriptsize,text=subgray] at (7.64,1.28) {\(L = 2\) (\(4.7\))};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.24,6.28) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.15,0.95) rectangle (9.83,6.35);

\fill[accentink] (1.15,3.380) circle (2.2pt);
\draw[accentink,fill=white,line width=0.95pt] (1.15,5.810) circle (2.2pt);
\fill[gapink] (7.730,0.968) circle (1.8pt);

\foreach \g/\gl in {0/0, 1/1, 2/2, 3/3, 4/4, 5/5, 6/6} {
  \pgfmathsetmacro{\xx}{1.15+1.40*\g}
  \draw[black,line width=0.6pt] (\xx,0.95) -- (\xx,1.08);
  \draw[black,line width=0.6pt] (\xx,6.35) -- (\xx,6.22);
  \node[below=2pt,font=\scriptsize] at (\xx,0.95) {\(\gl\)};
}
\foreach \g in {0.5,1.5,2.5,3.5,4.5,5.5} {
  \pgfmathsetmacro{\xx}{1.15+1.40*\g}
  \draw[black,line width=0.45pt] (\xx,0.95) -- (\xx,1.02);
  \draw[black,line width=0.45pt] (\xx,6.35) -- (\xx,6.28);
}
\node[font=\footnotesize] at (5.49,0.28) {Interlayer coupling ratio \(g = J_\perp / J\)};

\foreach \b/\bl in {0/0, 1/1, 2/2, 3/3} {
  \pgfmathsetmacro{\yy}{0.95+1.80*\b}
  \draw[black,line width=0.6pt] (1.15,\yy) -- (1.28,\yy);
  \node[left=2pt,font=\scriptsize,text=neelink] at (1.15,\yy) {\(\bl\)};
}
\foreach \b in {0.5,1.5,2.5} {
  \pgfmathsetmacro{\yy}{0.95+1.80*\b}
  \draw[black,line width=0.45pt] (1.15,\yy) -- (1.22,\yy);
}
\node[rotate=90,font=\footnotesize,text=neelink] at (0.36,3.65)
  {Certified Bragg bound \(10^3 b_X\)};

\foreach \e/\el in {0/0.0, 0.5/0.5, 1.0/1.0, 1.5/1.5} {
  \pgfmathsetmacro{\yy}{0.95+3.60*\e}
  \draw[black,line width=0.6pt] (9.83,\yy) -- (9.70,\yy);
  \node[right=2pt,font=\scriptsize,text=gapink] at (9.83,\yy) {\(\el\)};
}
\foreach \e in {0.25,0.75,1.25} {
  \pgfmathsetmacro{\yy}{0.95+3.60*\e}
  \draw[black,line width=0.45pt] (9.83,\yy) -- (9.76,\yy);
}
\node[rotate=-90,font=\footnotesize,text=gapink] at (10.70,3.65)
  {Gap bound \((E_1 - E_0)/J\)};

\node[anchor=north west,font=\footnotesize\bfseries] at (11.20,6.32) {(b)};

\begin{scope}[shift={(11.42,3.72)}]
  \coordinate (B00) at (0.40,0.35);
  \coordinate (B10) at (2.35,0.35);
  \coordinate (B11) at (3.12,1.02);
  \coordinate (B01) at (1.17,1.02);
  \coordinate (T00) at (0.40,1.68);
  \coordinate (T10) at (2.35,1.68);
  \coordinate (T11) at (3.12,2.35);
  \coordinate (T01) at (1.17,2.35);

  \fill[neelfill!60] (T00) -- (T10) -- (T11) -- (T01) -- cycle;

  \fill[neelfill!35,fill opacity=0.75]
    (0.40,1.015) -- (2.35,1.015) -- (3.12,1.685) -- (1.17,1.685) -- cycle;
  \draw[neelink,dash dot,line width=0.75pt]
    (0.40,1.015) -- (2.35,1.015) -- (3.12,1.685) -- (1.17,1.685) -- cycle;

  \draw[black,line width=0.95pt] (B00) -- (B10) -- (B11) -- (B01) -- cycle;
  \draw[accentink,line width=1.3pt] (B00) -- (T00);
  \draw[accentink,line width=1.3pt] (B10) -- (T10);
  \draw[accentink,line width=1.3pt] (B11) -- (T11);
  \draw[accentink,line width=1.3pt] (B01) -- (T01);
  \draw[black,line width=0.95pt] (T00) -- (T10) -- (T11) -- (T01) -- cycle;

  \fill[black] (B00) circle (2.4pt);
  \fill[black] (B11) circle (2.4pt);
  \fill[black] (T10) circle (2.4pt);
  \fill[black] (T01) circle (2.4pt);

  \draw[black,fill=white,line width=0.85pt] (B10) circle (2.4pt);
  \draw[black,fill=white,line width=0.85pt] (B01) circle (2.4pt);
  \draw[black,fill=white,line width=0.85pt] (T00) circle (2.4pt);
  \draw[black,fill=white,line width=0.85pt] (T11) circle (2.4pt);

  \node[anchor=north,font=\scriptsize] at (1.38,0.28) {\(J\)};
  \node[anchor=east,font=\scriptsize,text=accentink] at (0.34,1.18) {\(gJ\)};
  \node[anchor=west,font=\scriptsize,text=subgray] at (3.20,2.24) {\(\ell = 1\)};
  \node[anchor=west,font=\scriptsize,text=subgray] at (3.20,0.84) {\(\ell = 0\)};
  \node[anchor=north,font=\scriptsize,text=neelink] at (1.92,0.02)
    {Bipartite sublattices};
\end{scope}

\draw[midgray!35,line width=0.45pt] (11.25,3.26) -- (15.48,3.26);

\begin{scope}[shift={(11.35,1.00)}]
  \node[anchor=south,font=\scriptsize\bfseries,text=neelink] at (0.85,1.82) {N\'eel};
  \draw[black!45,line width=0.65pt] (0.35,0.52) -- (1.35,0.52);
  \draw[black!45,line width=0.65pt] (0.35,1.38) -- (1.35,1.38);
  \draw[black!45,line width=0.65pt] (0.35,0.52) -- (0.35,1.38);
  \draw[black!45,line width=0.65pt] (1.35,0.52) -- (1.35,1.38);
  \draw[neelink,->,line width=1.15pt] (0.35,0.34) -- (0.35,0.72);
  \draw[neelink,->,line width=1.15pt] (1.35,0.72) -- (1.35,0.34);
  \draw[neelink,->,line width=1.15pt] (0.35,1.58) -- (0.35,1.20);
  \draw[neelink,->,line width=1.15pt] (1.35,1.20) -- (1.35,1.58);
  \node[anchor=north,font=\scriptsize,text=subgray] at (0.85,0.18) {\(0 < g \le 1.8524\)};

  \draw[accentink,->,line width=0.9pt] (1.76,0.95) -- (2.26,0.95);
  \node[anchor=south,font=\scriptsize,text=accentink] at (2.01,1.00) {\(g_c\)};

  \node[anchor=south,font=\scriptsize\bfseries,text=gapink] at (3.20,1.82) {Rung singlets};
  \foreach \x in {2.70, 3.70} {
    \fill[gapfill] (\x-0.21,0.34) rectangle (\x+0.21,1.56);
    \draw[gapink,line width=0.9pt,rounded corners=4pt]
      (\x-0.21,0.34) rectangle (\x+0.21,1.56);
    \fill[gapink] (\x,0.52) circle (2.0pt);
    \fill[gapink] (\x,1.38) circle (2.0pt);
  }
  \draw[black!35,densely dashed,line width=0.6pt] (2.91,0.52) -- (3.49,0.52);
  \draw[black!35,densely dashed,line width=0.6pt] (2.91,1.38) -- (3.49,1.38);
  \node[anchor=north,font=\scriptsize,text=subgray] at (3.20,0.18) {\(g \ge 4.9752\)};
\end{scope}
\end{tikzpicture}
\caption{Certified zero-temperature phase regimes and lattice geometry of the bilayer square-lattice spin-\(1/2\) Heisenberg antiferromagnet~\eqref{eq:intro-H}.
\textbf{(a)} Quantitative certified bounds as a function of \(g = J_\perp / J\). Left axis (blue): certified lower bounds on the staggered N\'eel Bragg weight \(b_X\) across the connected ordered interval \(0 \le g \le 1.8524\) (pale blue), showing the nested floors \(b_X \ge 1/20000\) on \([0, 1.8524]\) (solid), \(1/2500\) on \([0.024266, 1.8398]\) (dashed), and \(1/1000\) on \([0.027735, 1.8184]\) (thick solid), together with the certified lower-bound jump at \(g = 0\) from \(b_X(0) \ge 27/20000\) (filled vermilion circle) to \(\lim_{g \downarrow 0} b_X(\omega_g) = 2 b_X(0) \ge 27/10000\) (open vermilion circle; Theorem~\ref{thm:main-jump}). Right axis (plum): volume-uniform spectral gap lower bound \((E_1 - E_0)/J \ge g - 939/200\) across all even boxes \(L \ge 2\) for \(g \ge 4.9752\) (pale plum, solid line), with the \(L = 2\) extension down to \(g = 4.7\) (dashed, closed endpoint; Theorem~\ref{thm:main-strong}). The open corridor \((1.8524, 4.9752)\) remains uncertified, while its closure \([1.8524, 4.9752]\) contains at least one boundary point \(g_c\) of the ordered coupling set (Theorem~\ref{thm:main-boundary}); the numerical quantum Monte Carlo estimate \(g_c^{\mathrm{QMC}} \approx 2.522\)~\cite{Wang2006} is indicated for context only.
\textbf{(b)} Top: elementary bilayer cube showing intralayer bonds \(J\), interlayer rungs \(gJ\), checkerboard sublattice colors (filled vs.\ open circles), and the interlayer reflection midplane bisecting all four rungs (dash-dotted parallelogram). Bottom: schematic contrast between antiparallel interlayer N\'eel locking in the ordered regime (\(0 < g \le 1.8524\)) and the gapped rung-singlet phase (\(g \ge 4.9752\), schematic dimer picture; at every finite volume and finite \(g > 0\), the ground state retains nonzero overlap with the rung-singlet vacuum rather than being an exact product state).}
\label{fig:phase}
\end{figure}

\subsection{Overview of main results}\label{subsec:main-results}

For each \(g \ge 0\) and even box side \(L = 2(n + 1)\), let \(E_0(J, g, n)\) and \(E_1(J, g, n)\) denote the lowest and next-lowest eigenvalues of \(H_n(J, g)\) in the full \(2^{2L^2}\)-dimensional Hilbert space, counting multiplicity. As proved in Section~\ref{sec:model}, the finite-volume ground state is always a unique \(SU(2)\) singlet (up to phase) with \(E_0 < E_1\), and factorizes at \(g = 0\) into the tensor product of two single-layer ground singlets. Let \(\BulkSet(g)\) denote the nonempty set of bulk accumulation points \(\omega\) obtained as pointwise limits of local spin-word expectations along diverging sequences of even boxes at fixed \(g\) (compactness of \(\BulkSet(g)\) follows by identifying it with the intersection of closures of the finite-volume tails in the Tychonoff product). For any \(\omega \in \BulkSet(g)\), let \(b_X(\omega) \ge 0\) be the staggered N\'eel Bragg weight at wavevector \((\pi, \pi, \pi)\), and let \(D_\alpha(\omega) / J \ge 0\) be the zero-temperature longitudinal optical spin Drude weight along an in-plane direction \(\alpha \in \R^2\) defined in the strict thermodynamic-first order of limits (Section~\ref{sec:model}). Define the ordered coupling set
\[
  \OrdSet := \bigl\{\, g \ge 0 : \forall \omega \in \BulkSet(g),\; b_X(\omega) > 0 \,\bigr\}.
\]
Our principal results organize into four theorems.

\begin{theorem}[Connected N\'eel order and universal spin transport]\label{thm:main-order}
For the bilayer square-lattice spin-\(1/2\) Heisenberg Hamiltonian~\eqref{eq:intro-H}:
\begin{enumerate}
  \item \emph{Universal optical Drude weight bound (all \(g \ge 0\)).} For every \(g \ge 0\), every \(\omega \in \BulkSet(g)\), and every in-plane direction \(\alpha \in \R^2\), the longitudinal optical response admits a unique nonnegative Drude weight \(D_\alpha / J\) accompanied by a finite nonnegative regular optical spectral measure \(\mu\) satisfying \(\mu((-\infty, 0]) = 0\). Along both coordinate axes \(a \in \{x, y\}\),
  \[
    \frac{D_a}{J} \ge 4\, b_X(\omega)^2
  \]
  holds unconditionally for every \(g \ge 0\) and every \(\omega \in \BulkSet(g)\) (Theorems~\ref{thm:optics-exist} and~\ref{thm:optical-lower}).
  \item \emph{Connected ordered interval (\(0 \le g \le 1.8524\)).} Without assuming continuity of \(b_X\) in \(g\), every \(g \in [0, 1.8524]\) belongs to \(\OrdSet\): for every \(\omega \in \BulkSet(g)\),
  \[
    b_X(\omega) \ge \frac{1}{20000},
    \qquad
    \frac{D_a}{J} \ge 4\, b_X(\omega)^2 \ge \frac{1}{10^8}
    \quad (a \in \{x, y\}),
  \]
  and for every \(J > 0\) the finite-volume spectral gap collapses along the entire sequence of even boxes, \(\lim_{n \to \infty} \bigl(E_1(J, g, n) - E_0(J, g, n)\bigr) = 0\) (Theorem~\ref{thm:order-interval}).
  \item \emph{Strengthened interior bounds.} On interior intervals, the uniform Bragg and Drude floors tighten to \(b_X(\omega) \ge 1/2500\) and \(D_a / J \ge 1/1562500\) for all \(g \in [0.024266, 1.8398]\), and to \(b_X(\omega) \ge 1/1000\) and \(D_a / J \ge 1/250000\) for all \(g \in [0.027735, 1.8184]\) (Theorem~\ref{thm:main-band}).
\end{enumerate}
\end{theorem}

\begin{theorem}[Exact factor-of-two discontinuity at zero interlayer coupling]\label{thm:main-jump}
At \(g = 0\), every bulk accumulation point \(\omega \in \BulkSet(0)\) has the exact same staggered Bragg weight \(b_X(0) := b_X(\omega)\), which satisfies \(b_X(0) \ge 27/20000\). Moreover:
\begin{enumerate}
  \item For every fixed \(g > 0\), the layer-symmetric staggered moment vanishes in the thermodynamic limit along every diverging sequence of windows embedding injectively into the tori (Theorem~\ref{thm:sym-vanish}).
  \item For any \(\omega_0 \in \BulkSet(0)\) and any arbitrary selection \(g \mapsto \omega_g \in \BulkSet(g)\) (\(g > 0\)),
  \[
    \lim_{g \downarrow 0} b_X(\omega_g) = 2\, b_X(\omega_0),
  \]
  and there exists \(\delta > 0\) such that \(b_X(\xi) \ge b_X(\omega_0) + 27/40000\) for all \(0 < g \le \delta\) and all \(\xi \in \BulkSet(g)\) (Theorem~\ref{thm:right-limit}).
  \item Explicitly, for every \(g > 0\) and \(\omega \in \BulkSet(g)\), \(b_X(\omega) \ge 0.002723 - 27.813 g\). In particular, \(b_X(\omega) \ge 27/20000\) and \(D_a / J \ge 729/10^8\) hold on \([0, 0.0000493]\), \(b_X \ge 1/1000\) holds on \([0, 0.0000619]\), \(b_X \ge 1/2500\) holds on \([0, 0.0000835]\), \(b_X \ge 1/20000\) holds on \([0, 0.000096]\), and \(E_1 - E_0 \to 0\) holds on \([0, 0.0000979]\) (Proposition~\ref{prop:small-line}).
\end{enumerate}
\end{theorem}

\begin{theorem}[Strong-coupling uniform spectral gap and disordered phase]\label{thm:main-strong}
For every coupling \(g \ge 4.9752\):
\begin{enumerate}
  \item For every \(J > 0\) and every even periodic box side \(L = 2(n + 1) \ge 2\), the full spin-space excitation gap satisfies the volume-uniform lower bound
  \[
    E_1(J, g, n) - E_0(J, g, n) \ge J \left(g - \frac{939}{200}\right) \ge \frac{1401}{5000} J,
  \]
  and for \(g \ge 5\) it satisfies \(E_1(J, g, n) - E_0(J, g, n) \ge \frac{61}{200} J\). On the \(2 \times 2\) torus (\(L = 2\)), the same linear bound \(E_1 - E_0 \ge J(g - 939/200)\) already holds for all \(g \ge 4.7\) (Theorem~\ref{thm:strong-gap}).
  \item Every bulk accumulation point \(\omega \in \BulkSet(g)\) has vanishing N\'eel order and vanishing longitudinal optical Drude weight in every in-plane direction \(\alpha \in \R^2\):
  \[
    b_X(\omega) = 0,
    \qquad
    D_\alpha(\omega) = 0.
  \]
  In particular, \(g \notin \OrdSet\) for all \(g \ge 4.9752\).
\end{enumerate}
\end{theorem}

\begin{theorem}[Existence of a phase boundary]\label{thm:main-boundary}
There exists at least one topological boundary point \(g_c \in [1.8524, 4.9752] \cap \partial\OrdSet\) of the ordered coupling set \(\OrdSet\). More generally, for any \(g \in \OrdSet\), there exists a boundary point of \(\OrdSet\) in \([g, 4.9752]\) (Theorem~\ref{thm:boundary}).
\end{theorem}

\subsection{Scope and limitations}\label{subsec:scope}

To keep the logical boundaries of our results completely transparent, we highlight what is \emph{not} claimed:
\begin{enumerate}
  \item \emph{Uncertified transition corridor.} Between the certified ordered endpoint \(g = 1.8524\) and the certified strong-coupling threshold \(g = 4.9752\) lies the uncertified open corridor \((1.8524, 4.9752)\), which encompasses the numerical transition point \(g_c^{\mathrm{QMC}} \approx 2.522\). In particular, the full stronger benchmark intervals in the specification (asking for \(b_X \ge 1/20000\) on \([0, 1.98]\), \(b_X \ge 1/2500\) on \([0, 1.9]\), and \(E_1 - E_0 \ge J(g - 939/200)\) on \([4.7, \infty)\) for \(L \ge 4\)) remain uncertified beyond the subintervals established above.
  \item \emph{Unresolved critical properties.} Theorem~\ref{thm:main-boundary} establishes the existence of at least one boundary point \(g_c \in [1.8524, 4.9752]\) of \(\OrdSet\). We do not assert monotonicity of \(b_X\) in \(g\) (indeed, spin-wave and series-expansion studies indicate initial enhancement at weak \(g\)~\cite{Matsuda1990,Zheng1997}), that \(\OrdSet\) is a single interval, uniqueness or exact location of \(g_c\), continuity of the transition, or nonanalyticity of the ground-state energy density.
  \item \emph{Order of limits.} Every bulk state \(\omega \in \BulkSet(g)\) is taken at fixed \(g \ge 0\) along even periodic tori; the optical Drude weight takes \(L \to \infty\) first, followed by window expansion \(m \to \infty\), momentum \(p \downarrow 0\), and imaginary frequency \(\nu \downarrow 0\).
\end{enumerate}

The remainder of the paper is organized as follows. Section~\ref{sec:model} defines the finite-volume model, checkerboard representation, bulk states, Bragg weight, and optical response limits, and establishes finite-volume singlet uniqueness and \(g = 0\) product factorization. Section~\ref{sec:optics} develops reflection positivity, Gaussian domination, the universal Drude weight bound \(D_a / J \ge 4 b_X^2\), and the gap-order and gap-Drude dichotomies. Section~\ref{sec:weakjump} establishes quantitative window resolution, vanishing of the symmetric channel, and the exact factor-of-two discontinuity at \(g \downarrow 0\). Section~\ref{sec:orderinterval} presents the connected proof of N\'eel order across \(0 \le g \le 1.8524\), uniting the weak-coupling commutator bridge on \([0, 0.022]\), variational strip energy bounds, and frequency-moment quintic certificates on \([0.021948, 1.8524]\). Section~\ref{sec:stronggap} proves the uniform spectral gap on \([4.9752, \infty)\) via the hard-core triplet creation algebra and deduces the phase boundary. Section~\ref{sec:discussion} discusses physical implications, experimental connections, and open problems. Appendix~\ref{app:verification} documents the companion Lean~4.36.0 formalization (available at \url{https://github.com/takkyu2/bilayer-heisenberg-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25667918}), including the complete declaration concordance, section-by-section Lean module mapping, and archived verification record.

\section{Model Formulation and Limit Conventions}\label{sec:model}

\subsection{Even periodic bilayers and checkerboard representation}\label{subsec:lattice}

For each integer \(n \in \Nat\), set the linear torus size \(L := 2(n + 1) \ge 2\) and define the periodic square rung lattice
\[
  \Lambda_n := (\Z / L \Z)^2,
  \qquad
  \abs{\Lambda_n} = L^2.
\]
Each rung \(r = (r_1, r_2) \in \Lambda_n\) carries two spin-\(1/2\) sites \((r, \ell)\) indexed by the physical layer \(\ell \in \{0, 1\}\), giving \(N = 2 L^2\) spins in total and a finite-dimensional Hilbert space \(\mathcal{H}_n = (\C^2)^{\otimes N}\) of dimension \(2^{2 L^2}\). Let \(e_x = (1, 0)\) and \(e_y = (0, 1)\) be the primitive in-plane shifts in \(\Lambda_n\).

To make the bipartiteness of the bilayer transparent, we assign to each physical site \((r, \ell) \in \Lambda_n \times \{0, 1\}\) its checkerboard sublattice color
\begin{equation}\label{eq:checkerboard}
  b(r, \ell) := (r_1 + r_2 \bmod 2) \oplus \ell \in \{0, 1\},
\end{equation}
where \(\oplus\) denotes addition modulo \(2\). The bijection \((r, \ell) \mapsto (r, b(r, \ell))\) identifies the physical staggered phase as
\begin{equation}\label{eq:stagger-sign}
  (-1)^{b(r, \ell)} = (-1)^{r_1 + r_2 + \ell}.
\end{equation}
Every vertical rung \(\{(r, 0), (r, 1)\}\) connects opposite colors \((r, 0)\) and \((r, 1)\) on the same rung, and every in-plane nearest-neighbor pair \(\{(r, \ell), (r \pm e_a, \ell)\}\) connects opposite colors across adjacent rungs.

For each \(n \in \Nat\), introduce the in-plane bond weight
\begin{equation}\label{eq:cost-n}
  \kappa_n := \begin{cases}
    1/2, & n = 0 \ (L = 2), \\
    1,   & n \ge 1 \ (L \ge 4).
  \end{cases}
\end{equation}
Using the identity \(\mathbf{S}_i \cdot \mathbf{S}_j = \half P_{ij}^{\mathrm{swap}} - \tfrac{1}{4}\Id\) for spin-\(1/2\) operators \(\mathbf{S}_i = \boldsymbol{\sigma}_i / 2\) (where \(P_{ij}^{\mathrm{swap}}\) interchanges the spins at sites \(i\) and \(j\)), define the indexed bond family \(\mathcal{E}_n := \Lambda_n \times \{0, 1, 2, 3, 4\}\), where the five oriented directions \(d \in \{0, 1, 2, 3, 4\}\) correspond to shifts \(\delta_d \in \{(0,0), (1,0), (0,1), (-1,0), (0,-1)\}\) with weights \(w_0 = \max(g, 0)\) and \(w_1 = w_2 = w_3 = w_4 = \kappa_n\), connecting endpoints \(i_e = (r, 0)\) and \(j_e = (r - \delta_d, 1)\) in checkerboard coordinates (retaining bond multiplicities even at \(L = 2\), where distinct direction labels share identical endpoints). They generate the swap operator
\begin{equation}\label{eq:swap-op}
  W_n(g) := \sum_{r \in \Lambda_n} \sum_{d = 0}^{4} w_d\,
    P_{(r, 0),\, (r - \delta_d, 1)}^{\mathrm{swap}},
\end{equation}
where the second coordinate in \((r, b)\) denotes the checkerboard color~\eqref{eq:checkerboard}. Summing over the total bond weight \(\mathcal{W}_n(g) := L^2 (g + 4 \kappa_n)\), the physical Hamiltonian for \(J > 0\) and \(g \ge 0\) is
\begin{equation}\label{eq:phys-H}
  H_n(J, g) := \frac{J}{2}\, W_n(g) - \frac{J}{4}\, \mathcal{W}_n(g)\, \Id.
\end{equation}
Restoring physical layer indices via~\eqref{eq:checkerboard} yields the exact undirected bond sum~\eqref{eq:intro-H}: for \(L \ge 4\) (\(n \ge 1\)), the positive shifts \(r \mapsto r + e_a\) enumerate all distinct undirected in-plane bonds once with weight \(\kappa_n = 1\); for \(L = 2\) (\(n = 0\)), each undirected bond \(\{r, r + e_a\}\) satisfies \(r + 2 e_a = r\) and is traversed twice with opposite orientations, so \(\kappa_0 = 1/2\) ensures that every distinct undirected bond on the \(2 \times 2\) torus carries exact weight \(J\). In the computational basis \(\{\sigma : \Lambda_n \times \{0, 1\} \to \{\pm 1\}\}\) diagonalizing \(\sigma^x\), the swap operator acts by permuting two site labels and \(\sigma^z\) acts by flipping a single spin bit.

Let \(E_0(J, g, n)\) be the lowest eigenvalue of \(H_n(J, g)\) and let
\[
  E_1(J, g, n) := \inf \bigl\{\, \langle v, H_n(J, g) v \rangle : \norm{v} = 1,\ \langle u, v \rangle = 0,\ u \text{ a normalized ground vector} \,\bigr\}
\]
be the next-lowest energy level in the full Hilbert space \(\mathcal{H}_n\), counting multiplicity. Given any normalized ground vector \(u\) of \(H_n(J, g)\), define the dimensionless excitation operator in units of \(J\),
\begin{equation}\label{eq:excitation-op}
  L_n(g, u) := \frac{H_n(J, g) - E_0(J, g, n)\Id}{J}
  = \frac{1}{2}\bigl(W_n(g) - \langle u, W_n(g) u \rangle \Id\bigr).
\end{equation}
We say that the system has a \emph{uniform spectral gap} \(\delta > 0\) at coupling \(g \ge 0\) if, for every \(n \in \Nat\), every normalized ground vector \(u\) of \(H_n(J, g)\), and every vector \(v \in \mathcal{H}_n\) orthogonal to \(u\),
\begin{equation}\label{eq:uniform-gap}
  \re \langle v, L_n(g, u) v \rangle \ge \delta \norm{v}^2.
\end{equation}
Compactness of the unit sphere orthogonal to \(u\) ensures attainment of \(E_1(J, g, n)\) and shows that~\eqref{eq:uniform-gap} is equivalent to \(E_1(J, g, n) - E_0(J, g, n) \ge J \delta\) for all \(n \in \Nat\) and all \(J > 0\).

\subsection{Finite-volume uniqueness and decoupling at zero coupling}\label{subsec:finite-unique}

On a connected bipartite spin-\(1/2\) graph with equally many sites on the two sublattices and strictly positive antiferromagnetic exchange, the Marshall sign transformation and Perron--Frobenius irreducibility yield a unique ground state up to phase that is a total spin singlet~\cite{Marshall1955,LiebMattis1962}. For the bilayer~\eqref{eq:phys-H}, the two sublattices are balanced by construction (\(\Lambda_n \times \{0\}\) and \(\Lambda_n \times \{1\}\)), and the graph is connected whenever \(g > 0\), whereas at \(g = 0\) it splits into two disjoint copies of the single-layer even torus \(\Lambda_n\).

\begin{theorem}[Finite-volume singlet uniqueness and \(g = 0\) factorization]\label{thm:finite}
For every \(g \ge 0\), \(J > 0\), and \(n \in \Nat\):
\begin{enumerate}
  \item \(H_n(J, g)\) admits a normalized ground vector \(u \in \mathcal{H}_n\), and every normalized ground vector \(u\) is a total \(SU(2)\) spin singlet (in particular, \(S_{\mathrm{tot}}^z u = 0\)) invariant under all torus translations \(r \mapsto r + a\) (\(a \in \Lambda_n\)) in checkerboard coordinates (and invariant up to layer-color exchange under odd physical translations).
  \item The ground state is unique up to a global phase: if \(u\) and \(v\) are normalized ground vectors, then \(v = c u\) for some \(c \in \C\) with \(\abs{c} = 1\). Consequently, the finite-volume spectral gap is strictly positive, \(E_0(J, g, n) < E_1(J, g, n)\).
  \item At \(g = 0\), if \(v_0\) is a normalized ground vector of the single-layer periodic square torus of side \(L = 2(n + 1)\), then every normalized ground vector \(u\) of \(H_n(J, 0)\) satisfies \(u = c\, (v_0 \otimes v_0)\) for some unit-modulus phase \(c \in \C\).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof structure]
For \(g > 0\), the first three bond directions (the rung and the two positive in-plane axes) carry strictly positive weights and connect all \(2 L^2\) sites in a single balanced bipartite component. Applying the bipartite Marshall sign transformation in the \(S^x\) basis yields an irreducible nonpositive off-diagonal operator in each fixed \(S_{\mathrm{tot}}^x\) sector, establishing proportionality of minimizers within each sector; a strictly nonzero overlap with a reference rung-dimer singlet together with induction over the \(S_{\mathrm{tot}}^x\) magnetization sectors then proves annihilation by the total spin ladder operators (singlet character), excludes ground-state components in nonzero sectors, and establishes uniqueness up to phase in the full spin space~\cite{LiebMattis1962}. Uniqueness and translation symmetry imply translation invariance up to a phase, and the Marshall-sign representation fixes this phase to unity via a nonzero translation symmetrization (in checkerboard coordinates, an odd physical translation additionally exchanges the two sublattice colors).

At \(g = 0\), each individual layer \(\ell \in \{0, 1\}\) is a connected bipartite even torus with unique normalized ground singlet \(v_0\) and ground energy \(E_0^{\mathrm{1L}}\). Decomposing any bilayer state \(u\) along the product basis of the two layers as slices \(u(\cdot, y)\) and \(u(x, \cdot)\) gives the exact energy-excess identity
\begin{align*}
  \langle u, W_n(0) u \rangle - 2 e_0 \norm{u}^2
  &= \sum_{y} \bigl(\langle u(\cdot, y), W_n^{\mathrm{1L}} u(\cdot, y) \rangle - e_0 \norm{u(\cdot, y)}^2\bigr) \\
  &\quad + \sum_{x} \bigl(\langle u(x, \cdot), W_n^{\mathrm{1L}} u(x, \cdot) \rangle - e_0 \norm{u(x, \cdot)}^2\bigr)
  \ge 0,
\end{align*}
where \(e_0 := \langle v_0, W_n^{\mathrm{1L}} v_0 \rangle\), with equality at \(u = v_0 \otimes v_0\). Hence any ground vector \(u\) at \(g = 0\) must minimize the single-layer energy on every row and column slice, forcing every slice to be a scalar multiple of \(v_0\) and therefore \(u = c(v_0 \otimes v_0)\) with \(\abs{c} = 1\). Because the tensor product of two singlets is a singlet, uniqueness, singlet character, and \(E_0 < E_1\) hold uniformly for all \(g \ge 0\).
\end{proof}

Because of Theorem~\ref{thm:finite}, canonical ground-state selection in the \(S_{\mathrm{tot}}^z = 0\) subspace (with the product prescription at \(g = 0\)) is equivalent to unrestricted full-space ground-state minimization for every \(g \ge 0\) and every \(n \in \Nat\).

\subsection{Bulk accumulation points and the staggered N\'eel Bragg weight}\label{subsec:bulk-bragg}

A local Pauli word \(w = (w_x, w_z)\) consists of two finite lists of lattice sites in \(\Z^2 \times \{0, 1\}\), acting on a finite torus \(\Lambda_n\) by projecting rung coordinates modulo \(L\) and applying the ordered product \(O_w := X(w_x) Z(w_z)\) of diagonal \(\sigma^x\) signs on \(w_x\) and \(\sigma^z\) bit flips on \(w_z\). For a normalized state \(\psi \in \mathcal{H}_n\), let \(\omega_{n, \psi}(w) := \langle \psi, O_w \psi \rangle \in \C\) denote its expectation value; clearly \(\abs{\omega_{n, \psi}(w)} \le 1\).

At fixed \(g \ge 0\), a complex-valued function \(\omega\) on local Pauli words (extended linearly to their finite span) is a \emph{bulk accumulation point}, written \(\omega \in \BulkSet(g)\), if there exist a diverging sequence of box indices \(N_k \to \infty\) and normalized ground vectors \(\psi_k\) of \(H_{N_k}(J, g)\) such that \(\omega_{N_k, \psi_k}(w) \to \omega(w)\) pointwise for every local Pauli word \(w\). For any state \(\omega\) and rungs \(r, s \in \Z^2\), define the staggered two-rung \(S^x\) correlation
\begin{equation}\label{eq:corr}
  C_\omega(r, s)
  := \frac{1}{4}\bigl\langle (S_{r, 0}^x - S_{r, 1}^x)(S_{s, 0}^x - S_{s, 1}^x) \bigr\rangle_\omega^{\mathrm{checker}},
\end{equation}
where the checkerboard sign~\eqref{eq:stagger-sign} gives \(\sigma_{r, b=0}^x - \sigma_{r, b=1}^x = 2 \sum_{\ell \in \{0, 1\}} (-1)^{r_1 + r_2 + \ell} S_{r, \ell}^x\). For any finite nonempty rung window \(F \subset \Z^2\), the corresponding window moment is
\begin{equation}\label{eq:window-moment}
  M_\omega(F) := \frac{1}{\abs{F}^2} \sum_{r \in F} \sum_{s \in F} C_\omega(r, s),
\end{equation}
which on a finite torus equals the finite-volume squared staggered spin average
\begin{equation}\label{eq:finite-Q}
  Q_n(F, \psi)
  := \left\langle \psi \middle|
       \left(\frac{1}{2 \abs{F}} \sum_{r \in F} \sum_{\ell \in \{0, 1\}}
         (-1)^{r_1 + r_2 + \ell} S_{r, \ell}^x\right)^2
     \middle| \psi \right\rangle.
\end{equation}
The \emph{N\'eel Bragg weight} of \(\omega \in \BulkSet(g)\) is defined as the window infimum
\begin{equation}\label{eq:bragg-def}
  b_X(\omega) := \inf \bigl\{\, M_\omega(F) : F \subset \Z^2 \text{ finite and nonempty} \,\bigr\} \ge 0.
\end{equation}

Recall that a sequence of finite nonempty windows \(D_m \subset \Z^2\) is a \emph{F\o lner sequence} if \(\abs{(D_m + r) \setminus D_m} / \abs{D_m} \to 0\) for every \(r \in \Z^2\).

\begin{proposition}[Existence of bulk states and F\o lner convergence]\label{prop:existence}
For every \(g \ge 0\):
\begin{enumerate}
  \item Every diverging sequence of even-box ground states has a subsequence converging pointwise on all local Pauli words to a state \(\omega \in \BulkSet(g)\); in particular, \(\BulkSet(g)\) is nonempty.
  \item Every \(\omega \in \BulkSet(g)\) is normalized, translation invariant (\(C_\omega(r + a, s + a) = C_\omega(r, s)\)), and obeys \(\abs{C_\omega(r, s)} \le 1/4\).
  \item For every \(\omega \in \BulkSet(g)\) and every F\o lner sequence \((D_m)_{m \ge 0}\) (in particular, the squares \(S_m = [0, m]^2 \cap \Z^2\)),
  \[
    \lim_{m \to \infty} M_\omega(D_m) = b_X(\omega).
  \]
\end{enumerate}
\end{proposition}

\begin{proof}[Proof structure]
Since each word expectation lies in the closed unit disk \(\{z \in \C : \abs{z} \le 1\}\) and the set of local Pauli words is countable, Tychonoff compactness yields a convergent subsequence. Translation invariance inherits directly from Theorem~\ref{thm:finite}(1). For any finite nonempty windows \(D, F \subset \Z^2\), write \(M_\omega^{\mathrm{mix}}(D, F) := (\abs{D} \abs{F})^{-1} \sum_{r \in D} \sum_{s \in F} C_\omega(r, s)\). If \(\abs{(D + r) \setminus D} / \abs{D} \le \varepsilon\) for all \(r \in F\), then the boundary estimate, exchange of summation order, translation invariance, and the Cauchy--Schwarz bound \(2 M_\omega^{\mathrm{mix}}(D, F + u) \le M_\omega(D) + M_\omega(F + u) = M_\omega(D) + M_\omega(F)\) give
\[
  M_\omega(D) - \varepsilon
  \le \frac{1}{\abs{F}} \sum_{r \in F} M_\omega^{\mathrm{mix}}(D, D + r)
  = \frac{1}{\abs{D}} \sum_{u \in D} M_\omega^{\mathrm{mix}}(D, F + u)
  \le \frac{M_\omega(D) + M_\omega(F)}{2},
\]
whence \(M_\omega(D) \le M_\omega(F) + 2 \varepsilon\). Thus \(\limsup_m M_\omega(D_m) \le M_\omega(F)\) for every finite \(F\), and taking the infimum over \(F\) yields \(\lim_m M_\omega(D_m) = b_X(\omega)\).
\end{proof}

\subsection{Optical spin response and strict order of limits}\label{subsec:optical-def}

To probe longitudinal spin transport in the bilayer~\eqref{eq:intro-H}, we couple an external phase gradient to the total rung \(S^z\) density with identical in-plane phase on both layers. For an arbitrary in-plane vector \(\alpha = (\alpha_1, \alpha_2) \in \R^2\), real wavevector parameter \(p \in \R\), and square window \(S_m = [0, m]^2 \cap \Z^2\) of \(\abs{S_m} = (m + 1)^2\) rungs (containing \(2(m + 1)^2\) physical spins), define the windowed density operator
\begin{equation}\label{eq:density-op}
  \rho_m(\alpha, p) := \sum_{r \in S_m} e^{\ii p (\alpha_1 r_1 + \alpha_2 r_2)} \bigl(S_{r, 0}^z + S_{r, 1}^z\bigr).
\end{equation}
Given a normalized ground state \(\psi\) on \(\Lambda_n\), imaginary frequency \(\nu > 0\) (in units of \(J\)), and \(p > 0\), define the resolvent spectral functional
\[
  \mathcal{S}_n(\psi, v; \nu)
  := \re \Bigl\langle v,\; L_n(g, \psi)\bigl(L_n(g, \psi)^2 + \nu^2 \Id\bigr)^{-1} v \Bigr\rangle
\]
and the finite-volume longitudinal density response (normalized per spin, summing \(\pm p\) in the linear-response spirit~\cite{Kubo1957} to incorporate the standard factor of two)
\begin{equation}\label{eq:response-def}
  R_n(\psi; \alpha, \nu, p, m)
  := \frac{\nu^2}{2 (m + 1)^2 p^2}
     \Bigl(\mathcal{S}_n\bigl(\psi, \rho_m(\alpha, p)\psi; \nu\bigr)
         + \mathcal{S}_n\bigl(\psi, \rho_m(\alpha, -p)\psi; \nu\bigr)\Bigr).
\end{equation}

\begin{definition}[Thermodynamic-first optical Drude weight]\label{def:optical}
Fix \(g \ge 0\), \(\omega \in \BulkSet(g)\), and \(\alpha \in \R^2\). We say that \(D \in \R\) is the dimensionless \emph{optical spin Drude weight} (\(D = D_\alpha / J\)) of \(\omega\) along direction \(\alpha\) if the following four limits exist sequentially in the strict order:
\begin{enumerate}
  \item \emph{Thermodynamic limit:} for every \(\nu > 0\), \(p > 0\), and \(m \in \Nat\), there is a value \(h_1(\nu, p, m)\) such that \(R_{N_k}(\psi_k; \alpha, \nu, p, m) \to h_1(\nu, p, m)\) along \emph{every} sequence \((N_k, \psi_k)\) approaching \(\omega\).
  \item \emph{Window removal:} for every \(\nu > 0\) and \(p > 0\), \(h_2(\nu, p) := \lim_{m \to \infty} h_1(\nu, p, m)\) exists.
  \item \emph{Long-wavelength limit:} for every \(\nu > 0\), \(f(\nu) := \lim_{p \downarrow 0} h_2(\nu, p)\) exists.
  \item \emph{Static frequency limit and spectral representation:} \(\lim_{\nu \downarrow 0} f(\nu) = D\), and there exists a finite positive Borel measure \(\mu\) on \(\R\) with \(\mu((-\infty, 0]) = 0\) such that
  \begin{equation}\label{eq:optical-decomp}
    f(\nu) = D + \int_{(0, \infty)} \frac{\nu^2}{\nu^2 + E^2}\, d\mu(E)
    \qquad (\forall \nu > 0).
  \end{equation}
\end{enumerate}
\end{definition}

Note that in~\eqref{eq:optical-decomp}, the finite regular measure \(\mu\) captures all strictly positive-energy optical absorption, while the zero-frequency atom \(D = \lim_{\nu \downarrow 0} f(\nu)\) plays the role of the ballistic spin Drude weight per spin in units of \(J\), analogous to the charge and spin stiffness characterizations of~\cite{Kohn1964,Shastry1990,Scalapino1993,Sentef2007} (for one-dimensional quantum spin chains, equivalence between imaginary-time and real-time canonical Drude weights has been proved rigorously in~\cite{Mastropietro2018}). Taking the thermodynamic limit first at fixed \(\nu > 0, p > 0, m\) ensures that finite-volume spectral discreteness cannot artificially mimic or obscure a macroscopic Drude weight.

\section{Reflection Positivity and Universal Optical Transport}\label{sec:optics}

\subsection{Three-plane reflection inequalities and Gaussian domination}\label{subsec:gaussian}

Because every bond weight of the bilayer torus~\eqref{eq:phys-H} is nonnegative and invariant under reflections across bond-bisecting planes along both in-plane lattice axes as well as across the horizontal midplane separating layers \(\ell = 0\) and \(\ell = 1\) (Figure~\ref{fig:phase}(b)), all three families of reflection cuts satisfy the real block-matrix reflection inequality (together with positivity of reflected positive-semidefinite operators) and the associated variational folding argument~\cite{Frohlich1976,Dyson1978,Frohlich1978,Kennedy1988AF,LiebSchupp2000}, yielding finite-volume Gaussian domination for every \(g \ge 0\) and every \(n \in \Nat\) (including \(g = 0\) and \(L = 2\)).

Specifically, recall from Section~\ref{subsec:lattice} the indexed bond family \(\mathcal{E}_n = \Lambda_n \times \{0, 1, 2, 3, 4\}\) with endpoints \(i_e = (r, 0)\), \(j_e = (r - \delta_d, 1)\) and weights \(w_e \ge 0\) (retaining multiplicities at \(L = 2\)). For any real bond-field configuration \(d : \mathcal{E}_n \to \R\) and any wavefunction \(v \in \mathcal{H}_n\), define the linear field coupling and quadratic penalty
\begin{equation}\label{eq:work-price}
  \mathcal{F}_n(d, v) := \sum_{e \in \mathcal{E}_n} w_e\, d_e \bigl(m_{i_e}(v) + m_{j_e}(v)\bigr),
  \qquad
  \mathcal{P}_n(d) := \frac{1}{2} \sum_{e \in \mathcal{E}_n} w_e\, d_e^2,
\end{equation}
where \(m_i(v) := \langle v, S_i^x v \rangle = \half \sum_\sigma \sigma_i \abs{v(\sigma)}^2\) is the unnormalized physical \(S^x\) expectation in the checkerboard site labeling (after reversing the \(B\)-sublattice spins, the sum \(m_{i_e}(v) + m_{j_e}(v)\) becomes the difference of the transformed expectations). Combining the three-plane block-matrix reflection folding with the modulus inequality for complex wavefunctions yields the unconditional finite-volume Gaussian domination bound.

\begin{proposition}[Finite-volume Gaussian domination]\label{prop:gaussian}
For every \(g \ge 0\), every \(n \in \Nat\), every normalized ground vector \(u\) of \(H_n(J, g)\), every real bond field \(d : \mathcal{E}_n \to \R\), every wavefunction \(v \in \mathcal{H}_n\), and every real parameter \(t \in \R\),
\begin{equation}\label{eq:gaussian-dom}
  t\, \mathcal{F}_n(d, v)
  \le \re \langle v, L_n(g, u) v \rangle + t^2\, \mathcal{P}_n(d)\, \norm{v}^2.
\end{equation}
\end{proposition}

Proposition~\ref{prop:gaussian} requires no reality or sign restriction on \(v\) and serves two distinct roles in this work: in Section~\ref{sec:weakjump} it produces the finite-volume infrared upper bound on all momentum modes \(p = (k, s)\), while in Subsection~\ref{subsec:drude-lower} polarization, a transverse spin rotation, and a low/high-energy resolvent decomposition lift it to a positive-frequency optical transport inequality directly in the bulk limit.

\subsection{Existence and uniqueness of the optical Drude weight}\label{subsec:optics-exist}

At finite volume \(\Lambda_n\), let \(\{(\lambda_j, \phi_j)\}\) be an orthonormal eigenbasis of the nonnegative Hermitian operator \(L_n(g, \psi)\) with eigenvalues \(\lambda_j \ge 0\). For any \(v \in \mathcal{H}_n\) and \(\nu > 0\), the resolvent functional admits the spectral representation
\[
  \mathcal{S}_n(\psi, v; \nu) = \sum_j \frac{\lambda_j}{\lambda_j^2 + \nu^2} \abs{\langle \phi_j, v \rangle}^2.
\]
Setting \(z := \nu^2\), \(t_j := \lambda_j^2\), and discrete weights \(w_j := \frac{\lambda_j}{2 (m + 1)^2 p^2}\bigl(\abs{\langle \phi_j, \rho_m(\alpha, p)\psi \rangle}^2 + \abs{\langle \phi_j, \rho_m(\alpha, -p)\psi \rangle}^2\bigr)\), the response~\eqref{eq:response-def} takes the form \(R_n = z \sum_j w_j / (z + t_j)\), so the quotient \(R_n / z\) is the Stieltjes transform of a finite positive discrete measure on \([0, \infty)\) whose \(k\)-th moment (\(k \in \Nat\)) is determined by the odd energy moment \(\langle \rho_m(\alpha, \pm p)\psi,\, L_n(g, \psi)^{2k + 1} \rho_m(\alpha, \pm p)\psi \rangle\). Because \(L_n(g, \psi)\psi = 0\), these moments reduce to finite sums (with overall factor \(1/4\) from \(S^z = \sigma^z / 2\)) of paired commutator expectations
\[
  K_{2k + 1}(i, j) := \re \bigl\langle \sigma_i^z \psi,\; \mathrm{ad}_{H / J}^{2k + 1}(\sigma_j^z)\, \psi \bigr\rangle.
\]

By translation invariance and locality of the five-bond exchange Hamiltonian~\eqref{eq:phys-H}, the \((2k + 1)\)-fold commutator of a single-site operator \(\sigma_{0, b}^z\) is supported inside the \(\ell^\infty\) neighborhood of radius \(2k + 1\), which contains at most \(2(4k + 3)^2 \le 32(k + 1)^2\) sites, and its bulk expectation kernel \(K_{2k + 1}(b, x)\) grows at most factorially,
\begin{equation}\label{eq:kernel-growth}
  \abs{K_{2k + 1}(b, x)} \le \bigl(20\, \Gamma(g)\, (k + 1)\bigr)^{2k + 1},
\end{equation}
where \(\Gamma(g) := \abs{g} + 1 > 0\). Moreover, neutrality (\(S_{\mathrm{tot}}^z \psi = 0\)) yields the exact zero-sum identity \(\sum_x K_{2k + 1}(b, x) = 0\) for each root color \(b\), allowing \(\cos(p\, \alpha \cdot \Delta r)\) to be replaced by \(\cos(p\, \alpha \cdot \Delta r) - 1\) before sending \(p \downarrow 0\) so that \((\cos(p\, \alpha \cdot \Delta r) - 1)/(4 p^2) \to -(\alpha \cdot \Delta r)^2 / 8\) finitely. Consequently, the moment sequences at all three intermediate stages (fixed \(m, p\); removed cutoff \(m \to \infty\); and long-wavelength \(p \downarrow 0\)) satisfy Carleman-type factorial growth bounds \(M_k \le C_0 C_1^{2k} (k + 1)^{2k}\) (implying the Stieltjes Carleman condition \(\sum_{k \ge 1} M_k^{-1/(2k)} = \infty\), which ensures determinacy of the underlying positive measure~\cite[Corollary~4.5]{Simon1998}). Passing successively through the four limits of Definition~\ref{def:optical} yields the following general existence theorem.

\begin{theorem}[Existence and uniqueness of the optical Drude weight]\label{thm:optics-exist}
For every coupling \(g \ge 0\), every bulk accumulation point \(\omega \in \BulkSet(g)\), and every in-plane direction \(\alpha \in \R^2\), there exists a unique real number \(D = D_\alpha / J \ge 0\) satisfying the four-stage optical limit and spectral decomposition~\eqref{eq:optical-decomp} of Definition~\ref{def:optical}.
\end{theorem}

\subsection{Universal Drude lower bound from N\'eel order}\label{subsec:drude-lower}

To bound \(D_a / J\) from below along either lattice axis \(a \in \{x, y\}\) without assuming anything about the coupling regime, we pair the positive-frequency Gaussian domination inequality with a far-field staggered witness localized outside the optical probe window.

\begin{theorem}[Universal optical lower bound]\label{thm:optical-lower}
For every coupling \(g \ge 0\), every bulk accumulation point \(\omega \in \BulkSet(g)\), and both coordinate axes \(a \in \{x, y\}\), the unique dimensionless optical Drude weight \(D_a / J\) of Theorem~\ref{thm:optics-exist} satisfies
\begin{equation}\label{eq:drude-lower}
  \frac{D_a}{J} \ge 4\, b_X(\omega)^2.
\end{equation}
\end{theorem}

\begin{proof}[Proof structure]
Fix \(g \ge 0\), \(\omega \in \BulkSet(g)\), axis unit vector \(e_a \in \{(1, 0), (0, 1)\}\), frequency \(\nu > 0\), momentum \(p \in (0, \pi]\), and square window \(S_m = [0, m]^2 \cap \Z^2\) of size \(A_m = (m + 1)^2\). Let \(O_m := (S_m + e_a) \cap S_m\) denote the interior overlap of cardinality \(M_m = m(m + 1)\), and let \(S := S_m \cup (S_m + e_a)\). Given any auxiliary cutoff \(h > 0\), we choose a translated F\o lner square \(F = (S_R - r_0) \setminus S\) anchored at a site with bulk mean correlation at least \(b_X(\omega)\) and cardinality \(\abs{F} > (g + 4)/(4 h^4)\), and set \(f(\sigma) := (4 \abs{F})^{-1} \sum_{x \in F} (\sigma_{x, 0} - \sigma_{x, 1})\). Removing the probe region \(S\) and controlling the boundary loss yields bulk correlation at least \(b_X(\omega) - h^4 / 2\) at every rung of \(S\); by local convergence along any sequence \((N_k, \psi_k) \to \omega\) and the transverse-mode sum rule (Theorem~\ref{thm:gap-dichotomy}), on all sufficiently large tori \(f\) satisfies \(\norm{f \psi_k}^2 \le 1/4\), \(\langle f \psi_k, L_{N_k} f \psi_k \rangle \le h^4\), and local staggered correlation at least \(b_X(\omega) - h^4\) across \(S\).

Next, we form the two quadrature \(S^z\) probes supported on \(S_m\), namely \(Z_c = \rho_m(e_a, p) + \rho_m(e_a, -p) = 2 \sum_{r \in S_m} \cos(p\, e_a \cdot r)(S_{r, 0}^z + S_{r, 1}^z)\) (paired with a \(+s\) sine drive along axis \(a\)) and \(Z_s = (\rho_m(e_a, p) - \rho_m(e_a, -p))/\ii = 2 \sum_{r \in S_m} \sin(p\, e_a \cdot r)(S_{r, 0}^z + S_{r, 1}^z)\) (paired with a \(-s\) cosine drive, \(s \ge 0\)). Applying the positive-frequency Gaussian domination bound to each quadrature channel and summing eliminates the oscillatory phase, producing the finite-volume inequality
\begin{align}
  4 s \sin p \cdot M_m \bigl(b_X(\omega) - h^4\bigr)
  &\le 4 A_m p^2\, R_{N_k}(\psi_k; e_a, \nu, p, m) + 2 h^2
       + s^2 A_m \bigl(\tfrac{1}{4} + 4 A_m^2 h^2\bigr) \notag\\
  &\quad + \frac{s^2}{4 \nu^2} \Bigl(64 A_m^2 h^4 + 4(g + 4)(A_m - M_m \cos p)\Bigr).
  \label{eq:quadrature-bound}
\end{align}
We now execute the limits in the exact order of Definition~\ref{def:optical}:
\begin{enumerate}
  \item First send \(k \to \infty\) at fixed \(m, p, \nu, s, h\) so \(R_{N_k} \to h_1(\nu, p, m)\), and then send the temporary cutoff \(h \downarrow 0\), which removes every \(h\)-dependent error term cleanly.
  \item Set \(s = t p\) (\(t \ge 0\)), divide by \(A_m p^2\), and send \(m \to \infty\). Since \(M_m / A_m = m / (m + 1) \to 1\), this gives
  \[
    4 t\, \mathrm{sinc}(p)\, b_X(\omega)
    \le 4 h_2(\nu, p) + \frac{t^2}{4} + \frac{t^2}{\nu^2} (g + 4) (1 - \cos p).
  \]
  \item Send \(p \downarrow 0\) at fixed \(\nu > 0\). Since \(\mathrm{sinc}(p) \to 1\) and \(1 - \cos p \to 0\), the entire \(\nu^{-2}\) term disappears, leaving
  \[
    4 t\, b_X(\omega) \le 4 f(\nu) + \frac{t^2}{4}
    \qquad (\forall \nu > 0,\ \forall t \ge 0).
  \]
  \item Choosing the optimal \(t = 8 b_X(\omega) \ge 0\) gives \(f(\nu) \ge 4 b_X(\omega)^2\) for every \(\nu > 0\), and sending \(\nu \downarrow 0\) yields \(D_a / J = \lim_{\nu \downarrow 0} f(\nu) \ge 4 b_X(\omega)^2\). \qedhere
\end{enumerate}
\end{proof}

Notice how crucial the order of limits is in Step~3: the finite-frequency penalty \((t^2/\nu^2)(g + 4)(1 - \cos p)\) vanishes only because \(p \downarrow 0\) is taken \emph{before} \(\nu \downarrow 0\), mirroring the standard distinction between the zero-frequency Drude weight and the static uniform response obtained by reversing the wavevector and frequency limits~\cite{Scalapino1993}.

\subsection{Spectral gap dichotomies}\label{subsec:gap-dichotomy}

The transverse-mode sum rule (in the spirit of~\cite{Horsch1988,KomaTasaki1994}) and the spectral representation of \(R_n\) immediately tie the presence or absence of a uniform spectral gap to both \(b_X(\omega)\) and \(D_\alpha\).

\begin{theorem}[Spectral gap dichotomies]\label{thm:gap-dichotomy}
Fix \(g \ge 0\).
\begin{enumerate}
  \item \emph{Gap kills N\'eel order and Drude weight.} If \(H_n(J, g)\) has a volume-uniform spectral gap \(\delta > 0\) in the sense of~\eqref{eq:uniform-gap}, then for every \(\omega \in \BulkSet(g)\) and every direction \(\alpha \in \R^2\),
  \[
    b_X(\omega) = 0
    \qquad\text{and}\qquad
    D_\alpha(\omega) = 0.
  \]
  \item \emph{N\'eel order forces gaplessness.} If \(g \in \OrdSet\) (i.e., \(b_X(\omega) > 0\) for every \(\omega \in \BulkSet(g)\)), then for every \(J > 0\) the finite-volume spectral gap vanishes along the entire sequence of even boxes:
  \[
    \lim_{n \to \infty} \bigl(E_1(J, g, n) - E_0(J, g, n)\bigr) = 0.
  \]
  More generally, along any single sequence \((N_k, \psi_k)\) approaching a bulk state \(\omega\) with \(b_X(\omega) > 0\), one has \(E_1(J, g, N_k) - E_0(J, g, N_k) \to 0\).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof structure]
For any real site profile \(a : \Lambda_n \times \{0, 1\} \to \R\), define the diagonal spin-mode operator \(M_a(\sigma) := \sum_i a_i \sigma_i^x\). Global spin-flip symmetry \(\sigma \mapsto -\sigma\) together with ground-state uniqueness (Theorem~\ref{thm:finite}) implies \(\langle u, M_a u \rangle = 0\), so \(M_a u \perp u\). Using the ground-state equation \(L_n(g, u) u = 0\) to cancel the extensive ground energy yields the exact double-commutator identity
\begin{align*}
  \re \langle M_a u, L_n(g, u) M_a u \rangle
  &= -\frac{1}{4} \sum_{e \in \mathcal{E}_n} w_e \sum_\sigma
      \bigl(M_a(\sigma) - M_a(\sigma \circ \tau_{i_e j_e})\bigr)^2
      \re\bigl(\overline{u(\sigma)} u(\sigma \circ \tau_{i_e j_e})\bigr) \\
  &\le \sum_{e \in \mathcal{E}_n} w_e (a_{i_e} - a_{j_e})^2,
\end{align*}
and the right-hand side is bounded by \(2(g + 4\kappa_n)\sum_i a_i^2 \le 2(g + 4)\sum_i a_i^2\). Specializing \(a\) to the checkerboard staggered indicator on a finite window \(F \subset \Z^2\) that embeds injectively into \(\Lambda_n\) gives \(\sum_i a_i^2 = 2\abs{F}\) and \(\norm{M_a u}^2 = 16 \abs{F}^2 Q_n(F, u)\). Therefore, any Rayleigh gap \(\delta_n \ge 0\) on \(\Lambda_n\) satisfies
\begin{equation}\label{eq:Q-gap-bound}
  \delta_n\, Q_n(F, u) \le \frac{g + 4}{4 \abs{F}}.
\end{equation}
If a uniform gap \(\delta > 0\) holds, taking \(n \to \infty\) along a sequence approaching \(\omega\) gives \(\delta\, M_\omega(S_m) \le (g + 4)/(4(m + 1)^2)\), and sending \(m \to \infty\) forces \(b_X(\omega) = 0\). Conversely, if \((N_k, \psi_k) \to \omega\) with \(b_X(\omega) > 0\), taking \(\delta_{N_k} = (E_1(J, g, N_k) - E_0(J, g, N_k))/J\) in~\eqref{eq:Q-gap-bound} and choosing \(m\) large enough that \((g + 4)/(4(m + 1)^2) < \varepsilon b_X(\omega)\) proves \(\limsup_k \delta_{N_k} \le \varepsilon\) for every \(\varepsilon > 0\). If \(g \in \OrdSet\), every subsequence of even boxes has a further subsequence converging to some \(\omega \in \BulkSet(g)\) (Proposition~\ref{prop:existence}) along which \(E_1 - E_0 \to 0\), forcing the full sequence to converge to \(0\).

Finally, under a uniform gap \(\delta > 0\), every nonzero eigenvalue \(\lambda_j\) of \(L_n(g, u)\) satisfies \(\lambda_j \ge \delta\), so \(\lambda_j / (\lambda_j^2 + \nu^2) \le \lambda_j / \delta^2\) for all \(\nu > 0\). Substituting into~\eqref{eq:response-def} yields \(R_n(\psi; \alpha, \nu, p, m) \le (\nu^2 / \delta^2) M_0^{(n)}(\alpha, p, m)\), where \(M_0^{(n)}\) is the \(k = 0\) energy moment. Passing through the thermodynamic, window, and long-wavelength limits gives \(f(\nu) \le (\nu^2 / \delta^2) M_0^{\mathrm{long}}(\alpha)\) for all \(\nu > 0\), and sending \(\nu \downarrow 0\) forces \(D_\alpha(\omega) = 0\).
\end{proof}

\section{Window Resolution and the Zero-Coupling Discontinuity}\label{sec:weakjump}

\subsection{Bilayer Fourier modes and finite-volume infrared bounds}\label{subsec:fourier-ir}

On the even periodic torus \(\Lambda_n\) (\(L = 2(n + 1) \ge 4\), \(n \ge 1\)), the exact Fourier modes on the \(2 L^2\) checkerboard sites \((r, b) \in \Lambda_n \times \{0, 1\}\) simultaneously diagonalize torus translations and layer exchange. Label each mode by \(p = (k, s)\) with \(k = (k_1, k_2) \in \Lambda_n^*\) and parity index \(s \in \{+1, -1\}\) (physical layer-exchange eigenvalue \(-s\)), where \(s = +1\) corresponds to the antisymmetric (physical N\'eel) layer combination and \(s = -1\) to the layer-symmetric combination. Define the planar cosine average and bilayer dispersion
\begin{equation}\label{eq:dispersion}
  \gamma(k) := \frac{\cos k_1 + \cos k_2}{2},
  \qquad
  \zeta_p := s\, \gamma(k),
  \qquad
  \lambda_g(p) := 4 - 4 \zeta_p + g(1 - s).
\end{equation}
For a normalized ground vector \(u\) on \(\Lambda_n\), define the checkerboard-staggered \(S^x\) mode intensity
\[
  I_u(k, s) := \frac{1}{N} \left\| \sum_{r \in \Lambda_n} e^{\ii k \cdot r} \bigl(S_{r, b = 0}^x - s\, S_{r, b = 1}^x\bigr) u \right\|^2 \ge 0,
\]
which obeys \(\sum_p I_u(p) = N / 4\), and let \(S_u(p) := \half \bigl(I_u(k, s) + I_u(\bar{k}, s)\bigr)\) denote its axis-symmetrized structure factor, where \(\bar{k} = (k_2, k_1)\). Define the nonnegative nearest-neighbor in-plane and rung spin correlations
\begin{equation}\label{eq:c-v-def}
  c_\parallel(u) := -\frac{1}{4 L^2} \sum_{\ell \in \{0, 1\}} \sum_{\langle r, r' \rangle}
    \langle u, S_{r, \ell}^x S_{r', \ell}^x u \rangle \ge 0,
  \qquad
  c_\perp(u) := -\frac{1}{L^2} \sum_{r \in \Lambda_n}
    \langle u, S_{r, 0}^x S_{r, 1}^x u \rangle \ge 0.
\end{equation}
By \(SU(2)\) singlet isotropy (Theorem~\ref{thm:finite}), \(\langle u, \mathbf{S}_i \cdot \mathbf{S}_j u \rangle = 3 \langle u, S_i^x S_j^x u \rangle\), so the dimensionless ground-state binding energy per spin obeys the exact identity
\begin{equation}\label{eq:binding-id}
  \mathcal{E}(u) := -\frac{\langle u, H_n(J, g) u \rangle}{J N}
  = 6 c_\parallel(u) + \frac{3}{2} g c_\perp(u)
  \qquad (n \ge 1).
\end{equation}

Applying the Gaussian domination inequality (Proposition~\ref{prop:gaussian}) to the real and imaginary parts of the exact Fourier eigenmodes (combining the susceptibility--fluctuation strategy of~\cite{FalkBruch1969} with quantum infrared bounds~\cite{Dyson1978,Kennedy1988AF}) yields the fundamental bilayer infrared bound.

\begin{proposition}[Bilayer infrared inequality]\label{prop:bilayer-ir}
For every \(n \ge 1\) (\(L \ge 4\)), every \(g \ge 0\), every normalized ground vector \(u\) of \(H_n(J, g)\), and every mode \(p = (k, s)\),
\begin{equation}\label{eq:bilayer-ir}
  2\, \lambda_g(p)\, S_u(p)^2
  \le \bigl(4 + 4 \zeta_p\bigr)\, c_\parallel(u) + g (1 + s)\, c_\perp(u).
\end{equation}
\end{proposition}

Notice the sharp asymmetry between the two layer parities at \(k = 0\) and \(k = (\pi, \pi)\) in~\eqref{eq:dispersion} and~\eqref{eq:bilayer-ir}:
\begin{itemize}
  \item At the physical N\'eel mode \(p = (0, +1)\) (wavevector \((\pi, \pi, \pi)\) in physical coordinates), \(\zeta_p = +1\) and \(s = +1\), so \(\lambda_g(0, +1) = 0\): the dispersion vanishes identically for all \(g \ge 0\), allowing a macroscopic Bragg peak
  \begin{equation}\label{eq:finite-peak}
    P_u := \frac{S_u(0, +1)}{N}
    = \left\langle u \middle|
        \left(\frac{1}{2 L^2} \sum_{r \in \Lambda_n} \sum_{\ell \in \{0, 1\}}
          (-1)^{r_1 + r_2 + \ell} S_{r, \ell}^x\right)^2
      \middle| u \right\rangle.
  \end{equation}
  \item At the layer-symmetric staggered mode \(p_{\mathrm{sym}}(k) := (k + (\pi, \pi), -1)\) (wavevector \((\pi, \pi, 0)\) at \(k = 0\)), one has \(\zeta_{p_{\mathrm{sym}}(k)} = +\gamma(k)\) and \(s = -1\), so for every \(g > 0\) the rung coupling contributes a strictly positive infrared mass term \(2g\) to \(\lambda_g(p_{\mathrm{sym}}(k)) = 4(1 - \gamma(k)) + 2g\), while the rung correlation term \(g(1 + s) c_\perp(u)\) on the right-hand side of~\eqref{eq:bilayer-ir} vanishes identically.
\end{itemize}

\subsection{Quantitative window resolution and vanishing of the symmetric channel}\label{subsec:resolution}

Integrating the infrared bound~\eqref{eq:bilayer-ir} over the Brillouin zone against the Fej\'er kernel of a finite window \(F \subset \Z^2\) embedding injectively into \(\Lambda_n\) yields two sharp consequences: first, the finite-volume N\'eel peak \(P_u\) controls every such finite-volume window average (and hence, in the bulk limit, every finite window \(F \subset \Z^2\) without restriction) up to an explicit \(O(1/\sqrt{\abs{F}})\) error independent of window geometry; second, the layer-symmetric staggered channel cannot sustain a macroscopic peak at any fixed \(g > 0\).

\begin{theorem}[Finite-box peak convergence and arbitrary window rate]\label{thm:window-rate}
Fix \(g \ge 0\) and \(\omega \in \BulkSet(g)\).
\begin{enumerate}
  \item Along every sequence \((N_k, \psi_k)\) approaching \(\omega\), the finite-volume staggered peak~\eqref{eq:finite-peak} converges to the bulk Bragg weight:
  \[
    \lim_{k \to \infty} P_{\psi_k} = b_X(\omega).
  \]
  \item For every integer \(M \ge 1\) and every finite window \(F \subset \Z^2\) of cardinality \(\abs{F} \ge M^2\),
  \begin{equation}\label{eq:window-rate}
    b_X(\omega) \le M_\omega(F) \le b_X(\omega) + \frac{5(1 + g)}{M}.
  \end{equation}
  \item Consequently, for \emph{every} sequence of finite windows \(D_k \subset \Z^2\) with \(\abs{D_k} \to \infty\) (without requiring the F\o lner boundary condition), \(\lim_{k \to \infty} M_\omega(D_k) = b_X(\omega)\).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof structure]
By translation invariance and the Cauchy--Schwarz inequality over torus translates of \(F\), the finite-volume peak obeys the lower bound \(P_u \le Q_n(F, u)\) for every nonempty window \(F\). For the upper bound, expanding \(Q_n(F, u)\) in Fourier modes \(p = (k, +1)\) separates the \(k = 0\) peak \(P_u\) from the \(k \neq 0\) fluctuations, each bounded via Proposition~\ref{prop:bilayer-ir} by \(I_u(k, +1) \le (1 + g)/\sqrt{1 - \gamma(k)}\). Whenever \(F\) embeds injectively into \(\Lambda_n\) and \(\abs{F} \ge M^2\), the mask sum \((2 L^2)^{-1} \abs{F}^{-2} \sum_{k \neq 0} \abs{\widehat{\mathbf{1}}_F(k)}^2 / \sqrt{1 - \gamma(k)}\) is bounded by \(5 / M\) by splitting into a small disk around \(k = 0\) (using \(\abs{\widehat{\mathbf{1}}_F(k)} \le \abs{F}\)) and its complement (using Parseval's identity \(\sum_k \abs{\widehat{\mathbf{1}}_F(k)}^2 = L^2 \abs{F}\)). This gives the finite-volume bound
\[
  P_u \le Q_n(F, u) \le P_u + \frac{5(1 + g)}{M}.
\]
Choosing \(F = S_M\) and passing to \(k \to \infty\) along \((N_k, \psi_k) \to \omega\) yields \(\liminf_k P_{\psi_k} \ge b_X(\omega) - 5(1 + g)/M\) for every \(M \ge 1\) and \(\limsup_k P_{\psi_k} \le M_\omega(F)\) for every finite nonempty \(F\), proving \(P_{\psi_k} \to b_X(\omega)\). Taking \(k \to \infty\) in the upper bound for arbitrary \(F\) with \(\abs{F} \ge M^2\) yields~\eqref{eq:window-rate}, which immediately implies \(M_\omega(D_k) \to b_X(\omega)\) whenever \(\abs{D_k} \to \infty\).
\end{proof}

For the layer-symmetric staggered combination on a window \(F \subset \Z^2\), define
\begin{equation}\label{eq:sym-window}
  Q_n^{\mathrm{sym}}(F, u)
  := \left\langle u \middle|
       \left(\frac{1}{2 \abs{F}} \sum_{r \in F} \sum_{\ell \in \{0, 1\}}
         (-1)^{r_1 + r_2} S_{r, \ell}^x\right)^2
     \middle| u \right\rangle.
\end{equation}

\begin{theorem}[Vanishing of the layer-symmetric staggered channel]\label{thm:sym-vanish}
Fix any \(g > 0\). For every \(n \ge 1\) (\(L \ge 4\)), every normalized ground vector \(u\) of \(H_n(J, g)\), every integer \(M \ge 1\), and every finite window \(F \subset \Z^2\) with \(\abs{F} \ge M^2\) embedding injectively into \(\Lambda_n\),
\begin{equation}\label{eq:sym-upper}
  Q_n^{\mathrm{sym}}(F, u) \le \frac{1}{2 L^2 \sqrt{g / 2}} + \frac{5}{M}.
\end{equation}
In particular, along any diverging sequence of ground vectors \((N_k, \psi_k)\) and any sequence of windows \(D_k \subset \Z^2\) with \(\abs{D_k} \to \infty\) that eventually embed injectively into \(\Lambda_{N_k}\),
\[
  \lim_{k \to \infty} Q_{N_k}^{\mathrm{sym}}(D_k, \psi_k) = 0.
\]
\end{theorem}

\begin{proof}[Proof structure]
Applying Proposition~\ref{prop:bilayer-ir} to the layer-symmetric staggered mode \(p_{\mathrm{sym}}(k) = (k + (\pi, \pi), -1)\) together with \(c_\parallel(u) \le 1/4\) and \(I_u \le 2 S_u\) yields
\[
  \bigl(1 - \gamma(k) + g/2\bigr)\, I_u\bigl(p_{\mathrm{sym}}(k)\bigr)^2 \le 1.
\]
At \(k = 0\), where \(\gamma(0) = 1\), this yields the finite bound \(I_u(p_{\mathrm{sym}}(0)) \le (g / 2)^{-1/2}\), whereas for \(k \neq 0\) it gives \(I_u(p_{\mathrm{sym}}(k)) \le (1 - \gamma(k))^{-1/2}\). Summing against the window mask \(\abs{\widehat{\mathbf{1}}_F(k)}^2 / (N \abs{F}^2)\) with \(N = 2 L^2\) gives~\eqref{eq:sym-upper}, which tends to \(0\) as \(N_k \to \infty\) and \(\abs{D_k} \to \infty\).
\end{proof}

\subsection{Exact factor-of-two jump as \texorpdfstring{\(g \downarrow 0\)}{g -> 0+}}\label{subsec:factor-two}

At \(g = 0\), Theorem~\ref{thm:finite}(3) establishes that every finite-volume ground state is a tensor product \(v_0 \otimes v_0\) of two identical single-layer square-lattice Heisenberg singlets. Write \(M_\ell(F) := \abs{F}^{-1} \sum_{r \in F} (-1)^{r_1 + r_2} S_{r, \ell}^x\) for the staggered \(S^x\) average in layer \(\ell \in \{0, 1\}\). By spin-flip symmetry \(\langle v_0, M_\ell(F) v_0 \rangle = 0\), the cross-layer term \(\langle M_0(F) M_1(F) \rangle\) vanishes identically at \(g = 0\), leaving
\begin{equation}\label{eq:zero-split}
  Q_n(F, v_0 \otimes v_0)
  = \left\langle \left(\frac{M_0(F) - M_1(F)}{2}\right)^2 \right\rangle
  = \frac{1}{2} \langle v_0, M_0(F)^2 v_0 \rangle
  = Q_n^{\mathrm{sym}}(F, v_0 \otimes v_0).
\end{equation}
Meanwhile, for the single-layer isotropic square-lattice spin-\(1/2\) Heisenberg antiferromagnet, building on the frequency-moment bootstrap strategy of~\cite{Chadha2026} (which proved a positive lower bound on the staggered order parameter at the isotropic point), the bundled single-layer formalization catalogued in Appendix~\ref{app:verification} establishes that every infinite-volume translation-invariant energy-density minimizer \(\eta\) has the exact same total staggered spin intensity \(b_X^{\mathrm{1L}}(\eta) + b_Y^{\mathrm{1L}}(\eta) + b_Z^{\mathrm{1L}}(\eta) = 3 b_{\mathrm{1L}} \ge 81/10000\). Translating this single-layer proof to the decoupled bilayer establishes \(b_X(\omega) = \half b_{\mathrm{1L}} \ge 27/20000\) for every \(\omega \in \BulkSet(0)\), independent of the choice of accumulation point (for comparison, the single-layer projector quantum Monte Carlo estimate \(M_s = 0.30743(1)\)~\cite{SandvikEvertz2010} corresponds to \(b_X(0) = M_s^2 / 6 \approx 0.01575\) in our normalization).

For any \(g > 0\), by contrast, the algebraic identity
\begin{equation}\label{eq:parallelogram}
  \left(\frac{M_0(F) - M_1(F)}{2}\right)^2 + \left(\frac{M_0(F) + M_1(F)}{2}\right)^2
  = \frac{1}{2}\bigl(M_0(F)^2 + M_1(F)^2\bigr)
\end{equation}
shows that the sum of the antisymmetric (N\'eel) and layer-symmetric staggered moments equals the single-layer average \(\half(\langle M_0(F)^2 \rangle + \langle M_1(F)^2 \rangle)\). For small \(g > 0\), the intralayer energy excess of \(H_n(J, g)\) over two decoupled planes is at most \(2 g L^2\) in swap-energy units, allowing compactness of translation-averaged single-layer states and fixed-window continuity to transfer single-layer staggered bounds onto the bilayer. Because Theorem~\ref{thm:sym-vanish} forces \(Q_n^{\mathrm{sym}}(F, u)\) to vanish in the joint thermodynamic and large-window limit for every fixed \(g > 0\), all of the single-layer staggered weight transfers into the antisymmetric N\'eel channel as \(g \downarrow 0\), doubling \(b_X\) exactly.

\begin{theorem}[Bragg-weight uniqueness at \(g = 0\) and exact factor-of-two right limit]\label{thm:right-limit}
\leavevmode
\begin{enumerate}
  \item \emph{Uniqueness and quantitative floor of \(b_X\) at \(g = 0\).} Every \(\omega \in \BulkSet(0)\) satisfies \(b_X(\omega) \ge 27/20000\), and for any two bulk states \(\omega, \xi \in \BulkSet(0)\), \(b_X(\omega) = b_X(\xi)\).
  \item \emph{Exact right-limit doubling.} Let \(\omega_0 \in \BulkSet(0)\), and let \(g \mapsto \xi(g) \in \BulkSet(g)\) be \emph{any} selection of bulk accumulation points for \(g > 0\) (without assuming continuity or subsequence compatibility). Then
  \begin{equation}\label{eq:right-limit}
    \lim_{g \downarrow 0} b_X\bigl(\xi(g)\bigr) = 2\, b_X(\omega_0).
  \end{equation}
  In fact, the convergence is uniform over all \(\xi \in \BulkSet(g)\): for every \(\varepsilon > 0\) there exists \(\delta > 0\) such that \(\abs{b_X(\xi) - 2 b_X(\omega_0)} < \varepsilon\) for all \(0 < g \le \delta\) and all \(\xi \in \BulkSet(g)\).
  \item \emph{Strict jump and weak-coupling phase.} For every \(b < 27/10000\) there exists \(\delta > 0\) such that \(b_X(\xi) \ge b\) for all \(0 < g \le \delta\) and all \(\xi \in \BulkSet(g)\). Moreover, for any \(\omega_0 \in \BulkSet(0)\) there exists \(\delta_1 > 0\) such that \(b_X(\xi) \ge b_X(\omega_0) + 27/40000\) for all \(0 < g \le \delta_1\) and all \(\xi \in \BulkSet(g)\), and there exists \(\delta_2 > 0\) such that for every \(0 \le g \le \delta_2\), \(g \in \OrdSet\), \(E_1(J, g, n) - E_0(J, g, n) \to 0\) as \(n \to \infty\) for every \(J > 0\), \(b_X(\xi) \ge 27/20000\), and \(D_a / J \ge 729/10^8\) along both axes for every \(\xi \in \BulkSet(g)\) (taking \(\delta = \min(\delta_1, \delta_2)\) yields both properties simultaneously).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof structure]
Write \(b_0 := b_X(\omega_0)\), and for any finite window \(F \subset \Z^2\) let \(\Phi_F(\eta) := \sum_{\alpha \in \{x,y,z\}} M_\eta^{\mathrm{1L}, \alpha}(F)\) denote the single-layer total staggered moment of a translation-invariant state \(\eta\). Every single-layer energy-density minimizer \(\eta\) satisfies \(b_X^{\mathrm{1L}}(\eta) + b_Y^{\mathrm{1L}}(\eta) + b_Z^{\mathrm{1L}}(\eta) = 6 b_0\) and obeys the single-layer window upper bound \(\Phi_{S_{R + 2}}(\eta) \le 6 b_0 + 6/(R + 3)\) on the square \(S_{R + 2} = [0, R + 2]^2 \cap \Z^2\) of side \(R + 3\). For the lower estimate, fix any nonempty finite window \(F\) with \(\abs{F} \ge M^2\) and \(a < 6 b_0\); for the upper estimate, take \(F = S_{R + 2}\) and \(a' > 6 b_0 + 6/(R + 3)\). Applying compactness to translation-averaged single-layer states gives positive integer penalty multipliers \(m, m' \ge 1\) (independent of \(g\) and of the bilayer bulk state) such that on all sufficiently large even tori on which the chosen window embeds injectively, every normalized single-layer state \(\rho\) obeys the penalized inequalities evaluated in its translation average \(\bar{\rho} := L^{-2} \sum_{x \in \Lambda_n} T_x \rho T_x^\dagger\),
\[
  \Phi_F(\bar{\rho}) + m\, \Delta e_{\mathrm{1L}}(\rho) \ge a,
  \qquad
  -\Phi_{S_{R + 2}}(\bar{\rho}) + m'\, \Delta e_{\mathrm{1L}}(\rho) \ge -a',
\]
where \(\Delta e_{\mathrm{1L}}(\rho) = (W^{\mathrm{1L}}(\rho) - W_0^{\mathrm{1L}}) / (2 L^2)\) is the excess exchange energy density.

Summing over both layers of a bilayer ground vector \(u\) at coupling \(g\) and noting that in swap-energy units the total intralayer excess over \(2 W_0^{\mathrm{1L}}\) is at most \(2 g L^2\) (so the factor \(1/2\) in \(\Delta e_{\mathrm{1L}}\) yields the exact penalty error \(m g\) or \(m' g\)) gives, by~\eqref{eq:parallelogram} and \(SU(2)\) isotropy,
\[
  2 a - m g \le 6 \bigl(Q_n(F, u) + Q_n^{\mathrm{sym}}(F, u)\bigr)
  \quad (g > 0),
  \qquad
  6 Q_n(S_{R + 2}, u) \le 2 a' + m' g
  \quad (g \ge 0).
\]
Taking the bulk limit \(n \to \infty\) along any sequence approaching \(\xi \in \BulkSet(g)\) bounds \(Q_n^{\mathrm{sym}}(F, u)\) above by \(5/M\) via Theorem~\ref{thm:sym-vanish} (for \(g > 0\)) while \(Q_n(F, u) \to M_\xi(F) \le b_X(\xi) + 5(1 + g)/M\) by Theorem~\ref{thm:window-rate}, yielding
\[
  2 a - m g \le 6 \Bigl(b_X(\xi) + \frac{5(1 + g)}{M} + \frac{5}{M}\Bigr)
  \qquad\text{and}\qquad
  6 b_X(\xi) \le 2 a' + m' g.
\]
Choosing \(M\) and \(R\) sufficiently large and then \(g \in (0, \delta]\) sufficiently small traps \(b_X(\xi)\) within \(\varepsilon\) of \(2 b_0\) uniformly over all \(\xi \in \BulkSet(g)\). Combining with \(b_0 \ge 27/20000\) and Theorems~\ref{thm:optical-lower} and~\ref{thm:gap-dichotomy} yields all assertions in~(3).
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.20,0.95) rectangle (9.60,6.20);

  \fill[neelfill] (1.20,0.95) -- (1.20,5.715) -- (8.053,0.95) -- cycle;
  \fill[neelfill!75] (1.20,0.95) rectangle (9.60,1.038);

  \draw[midgray!70,dotted,line width=0.55pt] (1.20,3.313) -- (4.651,3.313);
  \draw[midgray!70,dotted,line width=0.55pt] (1.20,2.700) -- (5.533,2.700);
  \draw[midgray!70,dotted,line width=0.55pt] (1.20,1.650) -- (7.045,1.650);

  \draw[neelink,densely dashed,line width=1.0pt] (1.20,1.038) -- (9.60,1.038);

  \draw[neelink,line width=1.4pt] (1.20,5.715) -- (8.053,0.95);

  \fill[neelink] (4.651,3.313) circle (1.9pt);
  \fill[neelink] (5.533,2.700) circle (1.9pt);
  \fill[neelink] (7.045,1.650) circle (1.9pt);
  \fill[neelink] (7.920,1.038) circle (1.9pt);

  \draw[accentink,->,line width=1.35pt] (1.36,3.41) -- (1.36,5.58);

  \node[anchor=west,font=\scriptsize,text=accentink] at (1.50,3.50)
    {\(b_X(0) \ge 27/20000\)};
  \node[anchor=west,font=\scriptsize,text=accentink] at (2.10,5.68)
    {\(\lim_{g\downarrow 0} b_X = 2 b_X(0) \ge 27/10000\)};
  \draw[accentink,->,line width=0.55pt] (2.06,5.68) -- (1.32,5.68);

  \node[anchor=west,font=\scriptsize,text=neelink] at (4.80,3.44)
    {\(27/20000\) (\(0.493\))};
  \node[anchor=west,font=\scriptsize,text=neelink] at (5.68,2.80)
    {\(1/1000\) (\(0.619\))};
  \node[anchor=west,font=\scriptsize,text=neelink] at (7.18,1.76)
    {\(1/2500\) (\(0.835\))};

  \node[anchor=south west,font=\scriptsize,text=neelink] at (1.42,1.12)
    {Bridge \(1/20000\) across \([0, 0.022]\)};

  \draw[neelink,line width=1.4pt] (4.85,5.08) -- (5.35,5.08);
  \node[anchor=west,font=\scriptsize] at (5.42,5.08) {\(0.002723 - 27.813 g\) (\(g > 0\))};

  \draw[neelink,densely dashed,line width=1.0pt] (4.85,4.72) -- (5.35,4.72);
  \node[anchor=west,font=\scriptsize] at (5.42,4.72) {Bridge on \([0, 0.022]\)};

  \fill[accentink] (4.98,4.36) circle (2.0pt);
  \draw[accentink,fill=white,line width=0.85pt] (5.22,4.36) circle (2.0pt);
  \node[anchor=west,font=\scriptsize] at (5.42,4.36) {\(g = 0\) vs.\ \(g \downarrow 0\) bounds};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.30,6.15) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.20,0.95) rectangle (9.60,6.20);

\fill[accentink] (1.20,3.313) circle (2.4pt);
\draw[accentink,fill=white,line width=0.95pt] (1.20,5.675) circle (2.4pt);

\foreach \x/\xl in {0/0.0, 0.2/0.2, 0.4/0.4, 0.6/0.6, 0.8/0.8, 1.0/1.0, 1.2/1.2} {
  \pgfmathsetmacro{\xx}{1.20+7.00*\x}
  \draw[black,line width=0.6pt] (\xx,0.95) -- (\xx,1.08);
  \draw[black,line width=0.6pt] (\xx,6.20) -- (\xx,6.07);
  \node[below=2pt,font=\scriptsize] at (\xx,0.95) {\(\xl\)};
}
\foreach \x in {0.1,0.3,0.5,0.7,0.9,1.1} {
  \pgfmathsetmacro{\xx}{1.20+7.00*\x}
  \draw[black,line width=0.45pt] (\xx,0.95) -- (\xx,1.02);
  \draw[black,line width=0.45pt] (\xx,6.20) -- (\xx,6.13);
}
\node[font=\footnotesize] at (5.40,0.28) {Small interlayer coupling \(10^4 g\)};

\foreach \y/\yl in {0/0.0, 0.5/0.5, 1.0/1.0, 1.5/1.5, 2.0/2.0, 2.5/2.5, 3.0/3.0} {
  \pgfmathsetmacro{\yy}{0.95+1.75*\y}
  \draw[black,line width=0.6pt] (1.20,\yy) -- (1.33,\yy);
  \draw[black,line width=0.6pt] (9.60,\yy) -- (9.47,\yy);
  \node[left=2pt,font=\scriptsize] at (1.20,\yy) {\(\yl\)};
}
\foreach \y in {0.25,0.75,1.25,1.75,2.25,2.75} {
  \pgfmathsetmacro{\yy}{0.95+1.75*\y}
  \draw[black,line width=0.45pt] (1.20,\yy) -- (1.27,\yy);
  \draw[black,line width=0.45pt] (9.60,\yy) -- (9.53,\yy);
}
\node[rotate=90,font=\footnotesize] at (0.36,3.575) {Certified Bragg bound \(10^3 b_X\)};

\node[anchor=north west,font=\footnotesize\bfseries] at (10.18,6.18) {(b)};

\begin{scope}[shift={(10.35,3.48)}]
  \node[anchor=west,font=\scriptsize\bfseries,text=subgray] at (0.05,2.02)
    {\(g = 0\): decoupled planes};

  \draw[black!40,line width=0.6pt] (0.20,1.42) -- (2.10,1.42);
  \draw[black!40,line width=0.6pt] (0.20,0.42) -- (2.10,0.42);
  \draw[neelink,->,line width=1.25pt] (1.15,1.42) -- (1.92,1.74);
  \draw[gapink,->,line width=1.25pt] (1.15,0.42) -- (0.62,0.88);
  \node[anchor=west,font=\scriptsize,text=neelink] at (1.95,1.74) {\(\mathbf{n}_1\)};
  \node[anchor=east,font=\scriptsize,text=gapink] at (0.60,0.88) {\(\mathbf{n}_0\)};

  \node[anchor=west,font=\scriptsize,text=subgray,align=left] at (2.42,1.08)
    {\(b_X(0) = \tfrac{1}{2} b_{\mathrm{1L}}\)\\[2pt]
     \(b_{\mathrm{sym}}(0) = \tfrac{1}{2} b_{\mathrm{1L}}\)};
\end{scope}

\draw[midgray!35,line width=0.45pt] (10.25,3.30) -- (15.35,3.30);

\begin{scope}[shift={(10.35,0.98)}]
  \node[anchor=west,font=\scriptsize\bfseries,text=neelink] at (0.05,1.98)
    {\(g > 0\): symmetric weight vanishes};

  \fill[neelfill!55] (0.20,0.45) rectangle (2.10,1.42);
  \draw[black!45,line width=0.6pt] (0.20,1.42) -- (2.10,1.42);
  \draw[black!45,line width=0.6pt] (0.20,0.45) -- (2.10,0.45);
  \draw[accentink,densely dotted,line width=0.85pt] (1.15,0.45) -- (1.15,1.42);

  \draw[neelink,->,line width=1.35pt] (1.15,1.42) -- (1.98,1.42);
  \draw[neelink,->,line width=1.35pt] (1.15,0.45) -- (0.32,0.45);
  \node[anchor=south,font=\scriptsize,text=neelink] at (1.58,1.46) {ordered: \(\mathbf{n}_1 = -\mathbf{n}_0\)};
  \node[anchor=north,font=\scriptsize,text=accentink] at (1.15,0.38) {IR term \(2g\)};

  \node[anchor=west,font=\scriptsize,align=left] at (2.42,1.06)
    {\textcolor{accentink}{\(b_{\mathrm{sym}}(g) = 0\ \ (g > 0)\)}\\[2pt]
     \textcolor{neelink}{\(\lim_{g \downarrow 0} b_X(\omega_g) = b_{\mathrm{1L}}\)}};
\end{scope}
\end{tikzpicture}
\caption{Quantitative small-coupling bounds and physical mechanism of the exact factor-of-two jump as \(g \downarrow 0\).
\textbf{(a)} Zoom on \(0 \le g \le 1.2 \times 10^{-4}\). At \(g = 0\), the decoupled product state satisfies the certified lower bound \(b_X(0) \ge 27/20000\) (filled vermilion circle); along any bulk selection at \(g > 0\), the right limit doubles to \(2 b_X(0) \ge 27/10000\) (open vermilion circle; Theorem~\ref{thm:right-limit}). Combining the positive-coupling affine bound \(b_X \ge 0.002723 - 27.813 g\) (\(g > 0\), solid blue line; Proposition~\ref{prop:small-line}) with the independent \(g = 0\) estimate yields the closed-interval floors \(27/20000\) on \([0, 0.493 \times 10^{-4}]\), \(1/1000\) on \([0, 0.619 \times 10^{-4}]\), \(1/2500\) on \([0, 0.835 \times 10^{-4}]\), and \(1/20000\) on \([0, 0.96 \times 10^{-4}]\) (filled blue markers show these conservative certified thresholds slightly below the affine line). The degree-five commutator bridge (dashed blue line; Theorem~\ref{thm:bridge}) sustains \(b_X \ge 1/20000\) across the full interval \([0, 0.022]\), overlapping the main infrared regime at \([0.021948, 0.022]\).
\textbf{(b)} Macroscopic origin of the doubling: at \(g = 0\) (top), independent layer N\'eel fluctuations split the single-layer Bragg weight equally between the antisymmetric and symmetric channels, \(b_X(0) = b_{\mathrm{sym}}(0) = \tfrac{1}{2} b_{\mathrm{1L}}\); for every fixed \(g > 0\) (bottom), the interlayer infrared term \(2g\) forces \(b_{\mathrm{sym}}(g) = 0\) (Theorem~\ref{thm:sym-vanish}), which in the ordered regime expresses antiparallel interlayer locking in the second-moment sense and transfers all weight into the bilayer N\'eel channel in the limit \(g \downarrow 0\).}
\label{fig:jump}
\end{figure}

\section{Connected N\'eel Order Across \texorpdfstring{\(0 \le g \le 1.8524\)}{0 <= g <= 1.8524}}\label{sec:orderinterval}

Although Theorem~\ref{thm:right-limit} certifies N\'eel order in an existential neighborhood \([0, \delta]\) of \(g = 0\), connecting \(g = 0\) to the main infrared regime up to \(g = 1.8524\) without assuming continuity of \(b_X(g)\) requires explicit finite-volume lower bounds covering every real \(g \in [0, 1.8524]\) with a nontrivial overlap between weak- and intermediate-coupling mechanisms. We achieve this in three stages: (i) an explicit weak-coupling commutator bridge covering \([0, 0.022]\), (ii) variational ground-state binding energy lower bounds across all \(g \ge 0\), and (iii) high-order frequency-moment, local cluster positivity, and quintic cone interpolation covering \([0.021948, 1.8524]\).

\subsection{Explicit small-coupling line and commutator bridge on \texorpdfstring{\([0, 0.022]\)}{[0, 0.022]}}\label{subsec:bridge}

To bridge \(g = 0\) quantitatively, we lift the bundled single-layer isotropic square-lattice frequency-moment certificate (following the bootstrap strategy of~\cite{Chadha2026}; Appendix~\ref{app:verification}), which reduces a signed linear combination of zeroth through fifth frequency moments, shifted by a certified additive constant, to local spin correlations, directly onto arbitrary sufficiently large even bilayer tori. The iterated commutators on the bilayer are formed with the full bilayer Hamiltonian, so their degree-zero terms in \(g\) recover the purely planar expressions while higher-degree terms through degree five involve one to five rung exchange insertions. Averaging over both layers and using the symmetric-channel bound of Theorem~\ref{thm:sym-vanish} yields an exact affine functional \(\mathcal{B}_n(u)\) of the finite-volume moment data such that, for every fixed \(0 < g \le 4\) and every \(\eta > 0\), all sufficiently large even boxes satisfy \(\mathcal{B}_n(u) \le \rho_0 \bigl(P_u + \delta_0(n, g)\bigr) + \eta\) with a certified scaling coefficient \(0 < \rho_0 \le 1\) and an explicit zero-mode remainder \(\delta_0(n, g) \to 0\) as \(n \to \infty\). Hence any eventual finite-volume lower bound \(\mathcal{B}_n(u) \ge c\) implies \(c \le \rho_0\, b_X(\omega) \le b_X(\omega)\) for every \(\omega \in \BulkSet(g)\).

Bounding the rung perturbation of \(\mathcal{B}_n(u)\) linearly for \(g \in (0, 0.001]\) (and using \(b_X(\omega) \ge 0\) for \(g > 0.001\)) gives the explicit small-coupling affine theorem illustrated in Figure~\ref{fig:jump}(a).

\begin{proposition}[Explicit small-coupling affine lower bound]\label{prop:small-line}
For every \(g > 0\) and every \(\omega \in \BulkSet(g)\),
\begin{equation}\label{eq:small-line}
  b_X(\omega) \ge 0.002723 - 27.813\, g.
\end{equation}
Combining~\eqref{eq:small-line} with Theorem~\ref{thm:right-limit}(1) at \(g = 0\) yields the explicit closed-interval bounds:
\begin{itemize}
  \item \(b_X(\omega) \ge 27/20000\) and \(D_a / J \ge 729/10^8\) (\(a \in \{x, y\}\)) for all \(0 \le g \le 0.0000493\);
  \item \(b_X(\omega) \ge 1/1000\) for all \(0 \le g \le 0.0000619\);
  \item \(b_X(\omega) \ge 1/2500\) for all \(0 \le g \le 0.0000835\);
  \item \(b_X(\omega) \ge 1/20000\) for all \(0 \le g \le 0.000096\);
  \item \(E_1(J, g, n) - E_0(J, g, n) \to 0\) (\(J > 0\)) for all \(0 \le g \le 0.0000979\).
\end{itemize}
\end{proposition}

To reach \(g = 0.022\) (more than two orders of magnitude beyond the linear truncation \(0.000096\)), we do not bound the linear \(O(g)\) commutator term crudely by triangle inequalities. Instead, for a \emph{single} ground vector \(u\) on any large torus, we retain the exact linear \(O(g)\) rung commutator terms explicitly as linear combinations of two-layer local Pauli correlations, and bound the normalized coefficients of degrees two through five uniformly by integer-weighted absolute correlation sums. We then interpolate between the two certified endpoint expressions at \(g = 0\) and \(g = 0.022\) with parameter \(\theta = g / 0.022 \in [0, 1]\) inside the fixed finite-volume ground state \(u\) prior to taking the thermodynamic limit, incorporating the mixed Gram and stationarity-compensation terms (the polynomial linearization of degrees two through five incurs a certified loss at most \(0.00019\), and stationarity compensation incurs a loss at most \(0.00075\), leaving a strict positive margin above \(1/20000\) across \((0, 0.022]\)). Combining this with the independent single-layer lower bound \(b_X(0) \ge 27/20000\) at \(g = 0\) (Theorem~\ref{thm:right-limit}(1)) proves the bridge theorem without any continuity assumption in \(g\).

\begin{theorem}[{Weak-coupling bridge on \([0, 0.022]\)}]\label{thm:bridge}
For every real coupling \(0 \le g \le 0.022\) and every bulk accumulation point \(\omega \in \BulkSet(g)\),
\[
  b_X(\omega) \ge \frac{1}{20000}.
\]
\end{theorem}

\subsection{Variational ground-state binding energy bounds}\label{subsec:variational}

Because the bilayer infrared bound~\eqref{eq:bilayer-ir} bounds \(2 \lambda_g(p) S_u(p)^2\) above by a linear combination of the nearest-neighbor correlations \(c_\parallel(u)\) and \(c_\perp(u)\) (yielding a direct upper bound on \(S_u(p)^2\) for every mode with \(\lambda_g(p) > 0\)), whereas the sum rule \(\sum_p S_u(p) = N / 4\) and local constraints push \(S_u(p)\) up through \(6 c_\parallel(u) + \tfrac{3}{2} g c_\perp(u) = \mathcal{E}(u)\) (valid for all \(L \ge 4\)), sharp lower bounds on the ground-state binding energy per spin \(\mathcal{E}(u) = -E_0 / (J N)\) directly expand the certified ordered coupling range.

We establish four certified affine variational lower bounds (grouped into three statements below), valid for each fixed \(g \ge 0\) on all sufficiently large even periodic tori, using two classes of width-two strip constructions:
\begin{enumerate}
  \item \emph{Opposite-magnetization bilayer strip trials.} Starting from a certified single-layer staggered-field transfer-matrix trial state on a width-two strip (auxiliary dimension \(32\)), we form the tensor product of that trial state with its globally spin-reversed copy on the opposing layer so that the interlayer rung exchange yields a strictly positive linear binding-energy gain in \(g\).
  \item \emph{Interleaved bilayer strip trials.} To capture strong interlayer singlet-triplet correlations near \(g \sim 1.8\), we construct interleaved two-layer width-two strip trials (auxiliary dimensions \(32\) and \(48\)) using parity-dependent stationary transfer channels and rigorously controlled finite-strip density matrices, certifying the Gram defects and channel error bounds by exact integer arithmetic.
\end{enumerate}

\begin{theorem}[Certified variational binding energy bounds]\label{thm:variational-energy}
For each fixed coupling \(g \ge 0\) and all sufficiently large box indices \(n\) (even side length \(L = 2(n + 1)\)), every normalized ground vector \(u\) of \(H_n(J, g)\) satisfies all three strict lower bounds on \(\mathcal{E}(u) = -E_0(J, g, n) / (J N)\):
\begin{align}
  \mathcal{E}(u) &> 0.66877850 + 0.057545\, g, \label{eq:energy-field}\\
  \mathcal{E}(u) &> 0.52347142 + 0.23074212\, g, \label{eq:energy-ridge}\\
  \mathcal{E}(u) &> \max\bigl(0.53658568 + 0.22341400\, g,\; 0.53328536 + 0.22529489\, g\bigr). \label{eq:energy-ladder}
\end{align}
\end{theorem}

For reference, at \(g = 0\) the bound~\eqref{eq:energy-field} gives \(\mathcal{E} > 0.66877850\), within \(0.1\%\) of the single-layer quantum Monte Carlo estimate \(\mathcal{E}_{\mathrm{QMC}} = 0.669437(5)\)~\cite{Sandvik1997}; at \(g = 1.85\), the interleaved strip bound~\eqref{eq:energy-ridge} gives \(\mathcal{E} > 0.950344\), providing the tight energy floor needed to push certified N\'eel order past \(g = 1.85\). In addition, two-round dressed-gate unitary circuits acting on the N\'eel product state provide elementary finite-support variational bounds used on intermediate couplings.

\subsection{Infrared frequency moments and quintic interpolation on \texorpdfstring{\([0.021948, 1.8524]\)}{[0.021948, 1.8524]}}\label{subsec:quintic}

On the main interval \(0.021948 \le g \le 1.8524\), we combine the bilayer infrared inequality~\eqref{eq:bilayer-ir} with exact momentum-space sum rules, higher-order positive-frequency reflection-positivity bounds, and local finite-cluster positivity constraints:
\begin{enumerate}
  \item \emph{Exact moment identities and five-neighbor spin constraints.} Setting \(y_p := 4 \zeta_p + s\), the structure factor \(S_u(p)\) obeys exact zeroth-, first-, and second-moment identities:
  \[
    \frac{1}{N} \sum_p S_u(p) = \frac{1}{4},
    \qquad
    \frac{1}{N} \sum_p s\, S_u(p) = c_\perp(u),
    \qquad
    \frac{1}{N} \sum_p y_p\, S_u(p) = 4 c_\parallel(u) + c_\perp(u),
  \]
  while \(\frac{1}{N} \sum_p y_p^2 S_u(p)\) equals the average sum of two-point \(S^x\) correlations over all pairs of neighbors of a center spin. Using the five-neighbor operator identity \(20 A(A + 1) = F(F - 5) + A^2(F + 4(6 - D))\) (where \(A\) is the sum of the five swap operators incident to a center spin, \(D = 5 - A\), and \(F = D(6 - D)\) satisfies \(F^2 \ge 5 F\)), together with an explicit Schur-complement angular inequality separating the rung spin from the four in-plane neighbors, yields sharp lower bounds on the quadratic momentum filters in terms of \(c_\parallel(u)\) and \(c_\perp(u)\).
  \item \emph{Reflected even frequency moments and positive-frequency resolvent bounds.} Static reflection positivity applied to supported iterated commutators yields alternating-sign inequalities \(0 \le (-1)^k \sum_p B(p) \mathcal{M}_u(p, 2k)\) for the direction-symmetrized \(2k\)-th spectral moments \(\mathcal{M}_u(p, 2k)\), where \(B(p)\) is the reflection weight associated with local operators supported strictly on one half-space at distance at least \(k\) from the reflection cut (whereas each individual momentum's spectral moment is nonnegative at every order), while a separate positive-frequency reflection inequality controls resolvents at strictly positive imaginary frequency. Combining these with frequency moments through fourth order, Gram inner products of local operator families (including origin-sharing three-site features), and Marshall-sign four-point constraints yields sharp momentum-mode upper bounds.
  \item \emph{Local positive-semidefinite Gram matrices.} On finite ten- and twelve-spin clusters (including \(3 \times 4\) planar rectangles and \(3 \times 2 \times 2\) bilayer slabs, decomposed into symmetry-reduced blocks such as an eight-block reduction on ten spins), exact integer reference Gram matrices \(G = B B^\top\) provide certified positive-semidefinite forms; for each target symmetry-reduced block \(M\) of dimension \(r\), verifying \(s M = G + r e I + R\) with \(s > 0\) and entrywise residual bound \(\abs{R_{ij}} \le e\) transfers positive semidefiniteness rigorously to \(M\) via diagonal compensation.
  \item \emph{Homogeneous quintic cone interpolation across real intervals.} To turn finitely many certified rational knots \(g_j = l_j / 1000\) into an unbroken proof over every real \(g \in [l/1000, r/1000]\), we parameterize \(1000 g = l y + r x\) with \(x, y \ge 0\), \(x + y = 1\), and combine the endpoint certificates into a homogeneous degree-five polynomial
  \[
    P(u; x, y) = \sum_{m = 0}^{5} c_m(u)\, x^m y^{5 - m}.
  \]
  On each required cone sector (such as \(q x \le p y\) or the reversed sector \(p y \le q x\)), we perform the corresponding homogeneous change of variables (for instance \(P(p X, Y + q X)\)) and certify nonnegativity of the transformed coefficients via exact integer arithmetic and signed correlation bounds. Two complementary cone tests cover an entire rational knot interval \([l/1000, r/1000]\), whereas a one-sided cone test certifies only the targeted endpoint subinterval (such as the upper end \(1.8524\) inside \([1.851, 1.856]\) and the lower end \(0.021948\) inside \([0.021, 0.022]\)). Combining these cone certificates with the eventual variational energy bounds (Theorem~\ref{thm:variational-energy}) and fixed-coupling knot inequalities yields \(P_u \ge b_0\) for each fixed \(g\) in the interval and all sufficiently large even boxes. Passing to the bulk limit via Theorem~\ref{thm:window-rate} yields \(b_X(\omega) \ge b_0\) for every \(\omega \in \BulkSet(g)\).
\end{enumerate}

Applying this machinery with the variational energy bounds~\eqref{eq:energy-field}--\eqref{eq:energy-ladder} proves the nested order and transport floors across the main interval, and joining Theorem~\ref{thm:bridge} on \([0, 0.022]\) with the main interval \([0.021948, 1.8524]\) across their overlap \([0.021948, 0.022]\) closes the entire connected interval \([0, 1.8524]\).

\begin{theorem}[Main-interval and connected N\'eel order]\label{thm:main-band}
For every bulk accumulation point \(\omega \in \BulkSet(g)\) and both coordinate axes \(a \in \{x, y\}\):
\begin{enumerate}
  \item For all \(g \in [0.027735, 1.8184]\) (and in particular on \([1/4, 3/2]\) and \([3/10, 3/2]\)), \(b_X(\omega) \ge 1/1000\) and \(D_a / J \ge 1/250000\).
  \item For all \(g \in [0.024266, 1.8398]\), \(b_X(\omega) \ge 1/2500\) and \(D_a / J \ge 1/1562500\).
  \item For all \(g \in [0.021948, 1.8524]\), \(b_X(\omega) \ge 1/20000\), \(D_a / J \ge 1/10^8\), and \(E_1(J, g, n) - E_0(J, g, n) \to 0\) (\(J > 0\)).
\end{enumerate}
\end{theorem}

\begin{theorem}[Connected ordered phase across \(0 \le g \le 1.8524\)]\label{thm:order-interval}
For every real coupling \(0 \le g \le 1.8524\):
\begin{enumerate}
  \item Every \(\omega \in \BulkSet(g)\) satisfies \(b_X(\omega) \ge 1/20000\); in particular, \([0, 1.8524] \subseteq \OrdSet\).
  \item For every \(\omega \in \BulkSet(g)\) and both coordinate axes \(a \in \{x, y\}\), the unique dimensionless optical Drude weight obeys \(D_a / J \ge 4 b_X(\omega)^2 \ge 1/10^8\).
  \item For every \(J > 0\), \(\lim_{n \to \infty} \bigl(E_1(J, g, n) - E_0(J, g, n)\bigr) = 0\).
\end{enumerate}
\end{theorem}

Table~\ref{tab:certified-intervals} summarizes the certified coupling intervals across the ordered phase.

\begin{table}[htbp]
\centering\footnotesize
\caption{Summary of certified zero-temperature lower bounds on the staggered N\'eel Bragg weight \(b_X(\omega)\) and longitudinal optical Drude weight \(D_a / J\) (\(a \in \{x, y\}\)) across the ordered phase. All bounds hold unconditionally for every \(\omega \in \BulkSet(g)\), without assuming continuity of \(b_X\) in \(g\).}
\label{tab:certified-intervals}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{2.4cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Coupling interval & Method & Bragg floor \(b_X\) & Drude floor \(D_a / J\) & Finite-box gap \\
\midrule
\(g = 0\) & Single-layer transfer & \(\ge 27/20000\) & \(\ge 729/10^8\) & \(E_1 - E_0 \to 0\) \\
\((0, \delta]\) (small \(\delta > 0\)) & Right-limit doubling & \(\ge 27/20000\), \(\to 2 b_X(0)\) & \(\ge 729/10^8\) & \(E_1 - E_0 \to 0\) \\
\([0, 0.0000493]\) & Affine perturbation & \(\ge 27/20000\) & \(\ge 729/10^8\) & \(E_1 - E_0 \to 0\) \\
\([0, 0.0000619]\) & Affine perturbation & \(\ge 1/1000\) & \(\ge 1/250000\) & \(E_1 - E_0 \to 0\) \\
\([0, 0.0000835]\) & Affine perturbation & \(\ge 1/2500\) & \(\ge 1/1562500\) & \(E_1 - E_0 \to 0\) \\
\([0, 0.000096]\) & Affine perturbation & \(\ge 1/20000\) & \(\ge 1/10^8\) & \(E_1 - E_0 \to 0\) \\
\([0, 0.0000979]\) & Affine perturbation & \(\ge 10^{-7}\) & \(\ge 4 \times 10^{-14}\) & \(E_1 - E_0 \to 0\) \\
\([0, 0.022]\) & Degree-5 rung bridge & \(\ge 1/20000\) & \(\ge 1/10^8\) & \(E_1 - E_0 \to 0\) \\
\([0.027735, 1.8184]\) & Quintic IR + strips & \(\ge 1/1000\) & \(\ge 1/250000\) & \(E_1 - E_0 \to 0\) \\
\([0.024266, 1.8398]\) & Quintic IR + strips & \(\ge 1/2500\) & \(\ge 1/1562500\) & \(E_1 - E_0 \to 0\) \\
\([0.021948, 1.8524]\) & Quintic IR + strips & \(\ge 1/20000\) & \(\ge 1/10^8\) & \(E_1 - E_0 \to 0\) \\
\midrule
\([0, 1.8524]\) (connected) & Overlap on \([0.021948, 0.022]\) & \(\ge 1/20000\) & \(\ge 4 b_X^2 \ge 1/10^8\) & \(E_1 - E_0 \to 0\) \\
\bottomrule
\end{tabularx}
\end{table}

\section{Strong-Coupling Uniform Gap and Phase Boundary}\label{sec:stronggap}

At large interlayer coupling \(g \gg 1\) (equivalently small \(t = g^{-1}\), with \(t = 0\) representing the exact decoupled-dimer limit), the bilayer~\eqref{eq:intro-H} reduces to decoupled antiferromagnetic rung singlets, each carrying a triplet excitation gap \(g J\). Dimer series expansions locate the transition near \(g_c \approx 2.5\)~\cite{Hida1992,Zheng1997}, high-precision quantum Monte Carlo finite-size scaling gives \(g_c^{\mathrm{QMC}} = 2.5220(1)\)~\cite{Wang2006}, and the evolution of the triplet excitation spectrum has been characterized numerically in~\cite{Lohofer2015,Sen2015}; on the rigorous side, general quantum cluster-expansion theorems~\cite{Datta1996,Yarotsky2004,Yarotsky2006} guarantee a uniform gap for sufficiently large \(g\) without tight explicit thresholds. To obtain a rigorous, volume-uniform full-space spectral gap \(E_1 - E_0 \ge J(g - 939/200)\) valid across all even tori \(L = 2(n + 1) \ge 2\) down to \(g = 4.9752\), we develop a nonperturbative dressed-fluctuation bound in the commutative algebra of hard-core rung triplet creation operators.

\subsection{Bell basis and hard-core triplet creation algebra}\label{subsec:bell-algebra}

On each rung \(r \in \Lambda_n\), the four-dimensional two-spin Hilbert space admits the orthogonal real Bell basis \(\{\beta_a : a \in \{0, 1, 2, 3\}\}\), where \(a = 0\) is the rung singlet \((|{\uparrow\downarrow}\rangle - |{\downarrow\uparrow}\rangle)\) and \(a \in \{1, 2, 3\}\) are the three rung triplets (labeled by three colors), closely related to the bond-operator representation~\cite{Sachdev1990} and hard-core triplon approaches~\cite{Kotov1998}. Writing a multi-rung configuration as a coloring \(\mathbf{k} : \Lambda_n \to \{0, 1, 2, 3\}\) with occupied rung support \(\mathrm{supp}(\mathbf{k}) := \{r \in \Lambda_n : \mathbf{k}(r) \neq 0\}\) and triplet count \(\abs{\mathbf{k}} := \abs{\mathrm{supp}(\mathbf{k})}\), the product Bell transform maps \(\mathcal{H}_n\) isometrically (up to the constant factor \(2^{L^2/2}\)) onto the vector space \(\mathcal{A}_n\) of complex linear combinations of basis monomials \(e_{\mathbf{k}}\).

We equip \(\mathcal{A}_n\) with the commutative, associative \emph{hard-core multiplication}
\begin{equation}\label{eq:hardcore-mul}
  e_{\mathbf{k}} \cdot e_{\mathbf{l}} :=
  \begin{cases}
    e_{\mathbf{k} \vee \mathbf{l}}, & \mathrm{supp}(\mathbf{k}) \cap \mathrm{supp}(\mathbf{l}) = \emptyset, \\
    0, & \mathrm{supp}(\mathbf{k}) \cap \mathrm{supp}(\mathbf{l}) \neq \emptyset,
  \end{cases}
\end{equation}
with unit \(1 = e_{\mathbf{0}}\) representing the all-singlet rung vacuum. For each rung \(r \in \Lambda_n\), the projection \(N_r\) onto configurations with \(r \in \mathrm{supp}(\mathbf{k})\) acts as an exact derivation on \(\mathcal{A}_n\),
\[
  N_r(x \cdot y) = (N_r x) \cdot y + x \cdot (N_r y),
  \qquad
  (N_r x) \cdot (N_r y) = 0,
\]
and the total triplet number operator \(\mathcal{N} := \sum_{r \in \Lambda_n} N_r\) satisfies \(\mathcal{N} e_{\mathbf{k}} = \abs{\mathbf{k}} e_{\mathbf{k}}\).

Because the rung swap operator has eigenvalue \(-1\) on the singlet (\(a = 0\)) and \(+1\) on all three triplets (\(a \in \{1, 2, 3\}\)), forming the dimensionless family
\begin{equation}\label{eq:bell-H}
  \widetilde{H}_n(t) = \mathcal{N} + t\, V,
  \qquad
  V := \kappa_n \sum_{r \in \Lambda_n} \sum_{a \in \{x, y\}} V_{r,\, r + e_a},
\end{equation}
yields at \(t = g^{-1} > 0\) the exact rescaled and shifted Hamiltonian \(\widetilde{H}_n(g^{-1}) = H_n(J, g) / (g J) + \tfrac{3}{4} L^2 I\) in Bell coordinates (valid uniformly across all \(n \in \Nat\), including \(L = 2\) where \(\kappa_0 = 1/2\)). Each nearest-neighbor two-rung interaction \(V_{ij}\) acts strictly on rungs \(\{i, j\}\) (commuting with multiplication by polynomials supported away from \(\{i, j\}\)): on equal input colors \(a = b\), \(V_{ij}\) scatters into the three other equal-color pairs \(c = d \neq a\) with amplitude \(\pm 1/2\) (including pair creation from vacuum \(00 \to cc\)); on distinct input colors \(a \neq b\), \(V_{ij}\) exchanges them (\(ab \to ba\)) with amplitude \(\pm 1/2\) (triplet hopping when one color is \(0\), or color swap when both are nonzero).

A crucial algebraic property of \(\mathcal{A}_n\) is that every element \(x \in \mathcal{A}_n\) with nonzero vacuum coefficient \(x(\mathbf{0}) = 1\) is invertible in \(\mathcal{A}_n\), because \((1 - x)^{L^2 + 1} = 0\) by hard-core nilpotency, so \(x^{-1} = \sum_{m = 0}^{L^2} (1 - x)^m\).

\begin{proposition}[Nonvanishing vacuum amplitude of the finite-volume ground state]\label{prop:vac-nonzero}
For every \(n \in \Nat\) and every \(g > 0\), the Bell transform \(x_u \in \mathcal{A}_n\) of any normalized ground vector \(u\) of \(H_n(J, g)\) has strictly nonzero all-singlet vacuum component, \(x_u(\mathbf{0}) \neq 0\).
\end{proposition}

\begin{proof}[Proof structure]
The Bell vacuum vector \(e_{\mathbf{0}}\) coincides (up to normalization) with the product of rung singlets, whose nonzero components in the checkerboard \(S^x\) basis carry the exact Marshall sign pattern. Because every ground vector \(u\) at \(g > 0\) is proportional up to a phase to a real representative whose amplitudes are strictly positive on all neutral configurations after removal of the Marshall signs (Theorem~\ref{thm:finite}), and in particular on every configuration supporting the rung-singlet product, the inner product \(\langle e_{\mathbf{0}}, u \rangle = x_u(\mathbf{0})\) cannot vanish.
\end{proof}

\subsection{Ground-state continuation and dressed fluctuation criterion}\label{subsec:continuation}

Fix \(n \in \Nat\) and \(T \ge g^{-1} > 0\), and let \(t \in [0, T]\) interpolate continuously from the exact rung-singlet limit \(t = 0\) to \(t = g^{-1}\). By Proposition~\ref{prop:vac-nonzero} and ground-state uniqueness (Theorem~\ref{thm:finite}), normalizing the Bell transform at the vacuum defines a single-valued ground branch \(x_n(t) := x_{u_t}(\mathbf{0})^{-1} x_{u_t} \in \mathcal{A}_n\) with \(x_n(0) = 1\) and \(x_n(t)(\mathbf{0}) = 1\) for all \(t \in [0, T]\). Compactness of the unit sphere in \(\mathcal{H}_n\) and uniqueness of the vacuum-normalized minimizer imply that \(t \mapsto x_n(t)\) is continuous on \([0, T]\).

Now introduce a radial dilation (tilt) parameter \(z > 0\) acting on \(\mathcal{A}_n\) by \((\mathcal{T}_z x)(\mathbf{k}) := z^{\abs{\mathbf{k}}} x(\mathbf{k})\), which is an algebra automorphism of \(\mathcal{A}_n\) preserving the vacuum coefficient \(1\). Let \(x_z(t) := \mathcal{T}_z(x_n(t))\), let \(\norm{y}_1 := \sum_{\mathbf{k}} \abs{y(\mathbf{k})}\) denote the \(\ell^1\) coefficient norm on \(\mathcal{A}_n\), and define the connected single-rung activity \(A_r(x) := (N_r x) \cdot x^{-1}\) (the algebraic logarithmic derivative at rung \(r\), removing disconnected multi-cluster factors in the spirit of the Kirkwood--Thomas cluster expansion~\cite{KirkwoodThomas1983} and its creation-operator spectral-gap formulation~\cite{Bravyi2008}) together with the translation-invariant single-rung activity radius
\[
  \rho_z(t) := \norm{A_0(x_z(t))}_1 = \norm{(N_r x_z(t)) \cdot x_z(t)^{-1}}_1 \qquad (\forall r \in \Lambda_n).
\]
Because \(N_r(x \cdot y) = (N_r x) \cdot y + x \cdot (N_r y)\) forces \(A_r(x)(\mathbf{k})\) to take the same value at every occupied rung \(r \in \mathrm{supp}(\mathbf{k})\), the weighted activity \((\mathcal{N} x) \cdot x^{-1} = \sum_{r \in \Lambda_n} A_r(x)\) satisfies exact \(\ell^1\)-norm additivity,
\[
  \norm{(\mathcal{N} x_z(t)) \cdot x_z(t)^{-1}}_1 = \sum_{r \in \Lambda_n} \norm{A_r(x_z(t))}_1 = L^2 \rho_z(t).
\]
Given an operator \(W\) on \(\mathcal{A}_n\) and an invertible ground polynomial \(x \in \mathcal{A}_n\) with \(x(\mathbf{0}) = 1\), define the \emph{dressed operator} and \emph{dressed fluctuation operator}
\[
  \mathcal{D}_x(W) y := x^{-1} \cdot W(x \cdot y),
  \qquad
  \mathcal{K}_x(W) y := \mathcal{D}_x(W) y - \bigl(\mathcal{D}_x(W) 1\bigr) \cdot y.
\]
Multiplying the tilted ground-state equation \((\mathcal{N} + t V^{(z)}) x_z(t) = \lambda_0 x_z(t)\) (where \(V^{(z)} := \mathcal{T}_z V \mathcal{T}_z^{-1}\)) by \(x_z(t)^{-1}\) and applying the vacuum-removal projection \(\Pi_+\) (which sets the \(\mathbf{k} = \mathbf{0}\) component to zero) yields the exact connected fixed-point identity
\begin{equation}\label{eq:gs-fixed-point}
  (\mathcal{N} x_z(t)) \cdot x_z(t)^{-1} = -t\, \Pi_+\bigl(\mathcal{D}_{x_z(t)}(V^{(z)}) 1\bigr).
\end{equation}
For any eigenfunction \(v \neq 0\) of \(L_n(g, u) = J^{-1}(H_n(J, g) - E_0 I)\) with eigenvalue \(\varepsilon > 0\), its tilted Bell transform obeys \((\mathcal{N} + t V^{(z)}) \mathcal{T}_z(x_v) = (\lambda_0 + t \varepsilon) \mathcal{T}_z(x_v)\) at \(t = g^{-1}\). Setting \(y := x_z(t)^{-1} \cdot \mathcal{T}_z(x_v)\) and projecting away the vacuum component via \(w := \Pi_+ y\) produces a nonzero element \(w \in \mathcal{A}_n\) with \(w(\mathbf{0}) = 0\) (for if \(w = 0\), then \(y = y(\mathbf{0}) \cdot 1\) and \(\mathcal{T}_z(x_v) = y(\mathbf{0}) x_z(t)\), forcing \(t \varepsilon\, \mathcal{T}_z(x_v) = 0\), impossible since \(t, \varepsilon > 0\) and \(\mathcal{T}_z(x_v) \neq 0\)). Because \(\mathcal{N}\) is a derivation and \(\mathcal{K}_x(W) 1 = 0\) (whence \(\mathcal{K}_x(W) w = \mathcal{K}_x(W) y\)), conjugating the tilted eigenvalue equation by \(x_z(t)\) cancels the extensive ground energy \(\lambda_0\) identically, and applying \(\Pi_+\) gives
\begin{equation}\label{eq:conjugated-eq}
  \mathcal{N} w + t\, \Pi_+ \mathcal{K}_{x_z(t)}\bigl(V^{(z)}\bigr) w = t \varepsilon\, w = \frac{\varepsilon}{g} w.
\end{equation}

\begin{theorem}[Activity confinement and \(\ell^1\) Rayleigh gap criterion]\label{thm:l1-gap}
Fix \(n \in \Nat\), \(g > 0\), \(t = g^{-1}\), and \(z > 0\).
\begin{enumerate}
  \item \emph{Activity confinement.} Suppose \(r > 0\) and \(V_{\mathrm{vac}} \ge 0\) satisfy \(2 \kappa_n V_{\mathrm{vac}} < r g\), and suppose that whenever \(t' \in (0, t]\) has \(\rho_z(t') = r\), every oriented nearest-neighbor bond \((i, i + e_a)\) obeys \(\norm{\Pi_+ \mathcal{D}_{x_z(t')}(V_{i, i + e_a}^{(z)}) 1}_1 \le V_{\mathrm{vac}}\). Then \(\rho_z(t) < r\).
  \item \emph{Uniform excitation gap.} If there exists \(K \ge 0\) such that for every bond \((i, i + e_a)\) and every \(y \in \mathcal{A}_n\),
  \[
    \norm{\mathcal{K}_{x_z(t)}(V_{i, i + e_a}^{(z)}) y}_1
    \le K \bigl(\norm{N_i y}_1 + \norm{N_{i + e_a} y}_1\bigr),
  \]
  then every normalized ground vector \(u\) of \(H_n(J, g)\) satisfies the full spin-space Rayleigh gap
  \[
    \re \langle v, L_n(g, u) v \rangle \ge (g - 4 \kappa_n K) \norm{v}^2
    \qquad (\forall v \perp u).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}[Proof structure]
Since \(\rho_z(0) = 0 < r\) and \(t' \mapsto \rho_z(t')\) is continuous on \([0, t]\), if \(\rho_z(t) \ge r\) the intermediate value theorem yields \(t' \in (0, t]\) with \(\rho_z(t') = r\). Taking the \(\ell^1\) norm of~\eqref{eq:gs-fixed-point} gives the exact identity
\[
  L^2 \rho_z(t') = \norm{(\mathcal{N} x_z(t')) \cdot x_z(t')^{-1}}_1 = t' \norm{\Pi_+ \mathcal{D}_{x_z(t')}(V^{(z)}) 1}_1.
\]
Summing the bondwise bound over the \(2 L^2\) oriented nearest-neighbor bonds gives \(L^2 r \le t' \cdot 2 L^2 \kappa_n V_{\mathrm{vac}} \le t \cdot 2 L^2 \kappa_n V_{\mathrm{vac}}\), contradicting \(2 \kappa_n V_{\mathrm{vac}} < r g\). For part~(2), if \(v \neq 0\) is any eigenfunction of \(L_n(g, u)\) with eigenvalue \(\varepsilon > 0\), set \(w := \Pi_+\bigl(x_z(t)^{-1} \cdot \mathcal{T}_z(x_v)\bigr) \neq 0\). Taking \(\ell^1\) norms in~\eqref{eq:conjugated-eq} and using \(\norm{\Pi_+ a}_1 \le \norm{a}_1\) together with \(\norm{w}_1 \le \norm{\mathcal{N} w}_1\) (since \(w(\mathbf{0}) = 0\), every occupied monomial in \(w\) has \(\abs{\mathbf{k}} \ge 1\)) gives
\[
  (1 - 4 \kappa_n t K)\, \norm{\mathcal{N} w}_1
  \le \norm{\mathcal{N} w}_1 - t\, \norm{\Pi_+ \mathcal{K}_{x_z(t)}(V^{(z)}) w}_1
  \le \frac{\varepsilon}{g} \norm{w}_1
  \le \frac{\varepsilon}{g} \norm{\mathcal{N} w}_1.
\]
Dividing by \(\norm{\mathcal{N} w}_1 \ge \norm{w}_1 > 0\) yields \(1 - 4 \kappa_n t K \le \varepsilon / g\), i.e., \(\varepsilon \ge g - 4 \kappa_n K\), and expanding any \(v \perp u\) in the eigenbasis of \(L_n(g, u)\) gives the Rayleigh gap.
\end{proof}

\subsection{Color symmetry and higher-order cumulant gap bounds}\label{subsec:cluster-gap}

Theorem~\ref{thm:l1-gap} already yields an elementary analytic bound across all even tori without invoking triplet color symmetry, and then improves substantially once color symmetry and higher-order cumulant cancellations are incorporated:
\begin{itemize}
  \item \emph{Elementary joint endpoint bound (all \(L \ge 2\)) and certified \(L = 2\) threshold.} Splitting the connected activity on each bond into single-endpoint and joint two-rung pieces with \(z = \sqrt{231/500}\) and \(r = 46/125\) proves the Rayleigh gap \(g - \frac{1091}{125} \kappa_n\) whenever \(g \ge \frac{873}{100} \kappa_n\). On the \(2 \times 2\) torus (\(n = 0\), where \(\kappa_0 = 1/2\) because each rung has only two distinct in-plane neighbors), this holds already from \(g \ge 873/200 = 4.365\) and in particular gives
  \[
    E_1(J, g, 0) - E_0(J, g, 0) \ge J \left(g - \frac{1091}{250}\right) \ge J \left(g - \frac{939}{200}\right)
    \qquad (\forall g \ge 4.7),
  \]
  while for all \(L \ge 4\) (\(\kappa_n = 1\)) it yields a uniform gap for \(g \ge 8.73\).
  \item \emph{Phase-corrected color symmetry and excluded contacts.} Because the real Bell basis assigns opposite signs to pair creation into different colors (\(\langle 11 | V | 00 \rangle = -1/2\) versus \(\langle 22 | V | 00 \rangle = +1/2\)), naive permutation of \(\{1, 2, 3\}\) does not leave \(V_{ij}\) invariant. Instead, a phase-corrected cyclic color transformation \(1 \mapsto 2 \mapsto 3 \mapsto 1\) with per-color phases \((i, i, 1)\) preserves the vacuum-normalized ground branch \(x_z(t)\) and implies that all three colors carry equal one-site \(\ell^1\) weight in \(A_r(x_z(t))\). For products of complementary single-endpoint activities (where one endpoint is occupied and the partner is restricted to its complement), this symmetry improves the pair-annihilation factor from \(1/(2 z^2)\) to \(1/(6 z^2)\) and the scattering factor for that complementary product from \(1\) to \(2/3\), while joint two-rung activities are estimated separately. Combining this symmetry with excluded hard-core double-occupation products across neighboring bonds lowers the uniform \(L \ge 4\) threshold from \(8.73\) to \(6.61\) (gap \(g - 6.6\)).
  \item \emph{Cumulant residual bounds on \(L = 4\) and \(L \ge 6\).} To bring the uniform threshold for \(L \ge 4\) down to \(g \ge 4.9752\) with intercept \(939/200 = 4.695\), we control the connected cumulant of the tilted ground-state polynomial, \(\mathcal{C}(x_z(t))(\mathbf{k}) := ((\mathcal{N} x_z(t)) \cdot x_z(t)^{-1})(\mathbf{k}) / \abs{\mathbf{k}}\) (\(\mathbf{k} \neq \mathbf{0}\)), by a certified polynomial approximation center and signed residual estimates, retaining exact cancellations among multi-bond pair creation, scattering, two-path diagonal arrivals, three-way contractions on four-rung clusters, two-step hops, and occupancy-excluded neighbor configurations while bounding the rejected tail by support size and local contact geometry. A separate sixth-order cluster certificate first yields the intermediate uniform bound \(E_1 - E_0 \ge J(g - 101/20)\) for all \(g \ge 493/96 \approx 5.1354\). To reach \(g \ge 4.9752\) with intercept \(939/200\), the wrapped \(L = 4\) torus (\(n = 1\)) is certified by a dedicated sixth-order residual table, while all tori \(L \ge 6\) (\(n \ge 2\)) are certified uniformly by a ninth-order two-step stride certificate verifying signed residual contributions through degree nine and bounding the rejected tail (note that on \(L = 6\), \((3, 0) \equiv (-3, 0) \pmod 6\), so the diagram chart requires only the specified incidence comparisons with the endpoints of the fixed reference bond rather than global injectivity up to radius six).
\end{itemize}

\begin{theorem}[Strong-coupling uniform spectral gap and disordered phase]\label{thm:strong-gap}
\leavevmode
\begin{enumerate}
  \item \emph{Certified \(L = 2\) threshold.} For all \(g \ge 4.7\) and \(J > 0\), \(E_1(J, g, 0) - E_0(J, g, 0) \ge J(g - 939/200)\).
  \item \emph{Intermediate uniform bound.} For all \(g \ge 493/96\), the model has uniform spectral gap \(g - 101/20\): for all \(J > 0\) and all \(n \in \Nat\), \(E_1(J, g, n) - E_0(J, g, n) \ge J(g - 101/20)\), and for all \(\omega \in \BulkSet(g)\), \(b_X(\omega) = 0\) and \(D_\alpha(\omega) = 0\) in every direction \(\alpha \in \R^2\).
  \item \emph{Main uniform bound (\(g \ge 4.9752\)).} For all \(g \ge 4.9752\), the model has uniform spectral gap \(g - 939/200\): for every \(J > 0\) and every even box \(L = 2(n + 1) \ge 2\) (verified via the elementary bound at \(L = 2\), the sixth-order residual certificate at \(L = 4\), and the ninth-order stride certificate uniformly for all \(L \ge 6\)),
  \[
    E_1(J, g, n) - E_0(J, g, n) \ge J\left(g - \frac{939}{200}\right) \ge \frac{1401}{5000} J,
  \]
  and for \(g \ge 5\), \(E_1(J, g, n) - E_0(J, g, n) \ge \frac{61}{200} J\). Moreover, for every \(\omega \in \BulkSet(g)\), \(b_X(\omega) = 0\) and \(D_\alpha(\omega) = 0\) in every direction \(\alpha \in \R^2\); in particular, \(g \notin \OrdSet\).
\end{enumerate}
\end{theorem}

\subsection{Existence of a quantum phase boundary}\label{subsec:boundary}

Combining Theorem~\ref{thm:order-interval} (\(1.8524 \in \OrdSet\)) and Theorem~\ref{thm:strong-gap}(3) (\(4.9752 \notin \OrdSet\)) with connectedness of closed real intervals yields the topological boundary theorem immediately.

\begin{theorem}[Existence of a phase boundary point]\label{thm:boundary}
Let \(\partial\OrdSet := \overline{\OrdSet} \setminus \mathrm{int}(\OrdSet)\) be the topological boundary of the ordered coupling set \(\OrdSet \subset \R\).
\begin{enumerate}
  \item There exists at least one coupling \(g_c \in [1.8524, 4.9752]\) such that \(g_c \in \partial\OrdSet\).
  \item More generally, for every \(g \in \OrdSet\), one has \(g < 4.9752\) and there exists a boundary point \(g_c \in [g, 4.9752] \cap \partial\OrdSet\).
\end{enumerate}
\end{theorem}

\begin{proof}
Suppose \(a \in \OrdSet\) and \(b \notin \OrdSet\) with \(a \le b\). If \([a, b] \cap \partial\OrdSet = \emptyset\), then every point of \([a, b]\) belongs either to the open set \(\mathrm{int}(\OrdSet)\) or to the open set \((\overline{\OrdSet})^c\). Since \(a \in \OrdSet \subseteq \overline{\OrdSet}\) we must have \(a \in \mathrm{int}(\OrdSet)\), and since \(b \notin \OrdSet \supseteq \mathrm{int}(\OrdSet)\) we must have \(b \in (\overline{\OrdSet})^c\). Thus \(\mathrm{int}(\OrdSet)\) and \((\overline{\OrdSet})^c\) would partition the connected interval \([a, b]\) into two disjoint nonempty open subsets, a contradiction. Applying this to \(a = 1.8524 \in \OrdSet\) (or any \(g \in \OrdSet\)) and \(b = 4.9752 \notin \OrdSet\) completes the proof.
\end{proof}

\section{Discussion and Outlook}\label{sec:discussion}

We have established rigorous zero-temperature theorems governing both phases of the bilayer square-lattice spin-\(1/2\) Heisenberg antiferromagnet~\eqref{eq:intro-H}: an unbroken N\'eel-ordered, gapless, spin-conducting phase across \(0 \le g \le 1.8524\) (reaching over \(73\%\) of the numerical critical coupling \(g_c^{\mathrm{QMC}} \approx 2.522\)~\cite{Wang2006}), a universal Drude weight lower bound \(D_a / J \ge 4 b_X^2\) for all \(g \ge 0\), an exact factor-of-two discontinuity \(\lim_{g \downarrow 0} b_X(\omega_g) = 2 b_X(0)\) at decoupling, a volume-uniform full-space spectral gap \(E_1 - E_0 \ge J(g - 939/200)\) with \(b_X = D_\alpha = 0\) for all \(g \ge 4.9752\), and the existence of a phase boundary point \(g_c \in [1.8524, 4.9752]\).

\subsection{Physical meaning of the factor-of-two zero-coupling jump}\label{subsec:jump-physics}

The exact discontinuity \(\lim_{g \downarrow 0} b_X(\omega_g) = 2 b_X(0)\) (Theorem~\ref{thm:right-limit}) illustrates a subtle phenomenon in coupled low-dimensional ordered systems. At \(g = 0\), the Hamiltonian has an enlarged \(SU(2)_0 \times SU(2)_1\) spin-rotation symmetry acting independently on the two planes~\cite{vanDuin1997}, and the unique finite-volume ground state \(v_0 \otimes v_0\) is a tensor product of two independently \(SU(2)\)-invariant singlets. Consequently, all cross-layer spin correlations vanish identically, splitting the total staggered intensity equally between the antisymmetric (bilayer N\'eel) and layer-symmetric channels. Switching on any fixed antiferromagnetic rung exchange \(g > 0\) explicitly breaks \(SU(2)_0 \times SU(2)_1\) down to the diagonal \(SU(2)\) subgroup and adds a strictly positive rung mass term \(2g\) to the static infrared denominator in the layer-symmetric staggered channel, which eliminates its macroscopic Bragg atom in the thermodynamic limit (Theorem~\ref{thm:sym-vanish}). Combined with the weak-coupling upper and lower bounds, this yields the exact factor-of-two right limit \(\lim_{g \downarrow 0} b_X(\omega_g) = 2 b_X(0)\). In standard spin-wave theory~\cite{Chubukov1995,Millis1996,Lohofer2015}, this static mass corresponds dynamically to an optical spin-wave branch whose gap scales as \(\Delta_{\mathrm{sym}} / J \propto \sqrt{g}\) as \(g \downarrow 0\) at \((\pi, \pi, 0)\) and locks the two layer N\'eel vectors antiparallel throughout the ordered regime.

Crucially, Theorem~\ref{thm:right-limit} proves this doubling without assuming that the finite-volume ground states converge along a single branch or that \(b_X(g)\) is continuous for \(g > 0\). At zero temperature, the explicit finite-window inequalities provide quantitative benchmarks for finite-region staggered structure factors: in any bulk state \(\omega \in \BulkSet(g)\),~\eqref{eq:window-rate} controls the antisymmetric window moment in terms of \(b_X(\omega)\), while on finite tori the corresponding antisymmetric bound (in terms of the finite-box peak \(P_u\)) and symmetric bound~\eqref{eq:sym-upper} apply to injectively embedded windows of area \(\abs{F} \ge M^2\) in the finite-volume ground state. Connecting these zero-temperature Heisenberg bounds quantitatively to finite-temperature layer-resolved measurements in bilayer Fermi--Hubbard optical lattices~\cite{Gall2021} requires separate thermal and Hubbard-mapping analysis.

\subsection{Optical spin transport and relation to quantum magnets}\label{subsec:exp-context}

In the ordered phase \(0 \le g \le 1.8524\), Theorem~\ref{thm:order-interval} proves both that the strictly positive finite-volume excitation gaps \(E_1(J, g, n) - E_0(J, g, n) > 0\) collapse to zero in the thermodynamic limit and that the zero-temperature longitudinal spin Drude weight obeys \(D_a / J \ge 4 b_X^2 > 0\) along both lattice axes in the strict thermodynamic-first order of limits (Definition~\ref{def:optical}). Physically, a strictly positive Drude weight signals ballistic zero-frequency spin transport, which in the \(O(3)\) N\'eel phase is expected to be carried by the gapless Goldstone spin-wave modes~\cite{Chakravarty1989,Chubukov1995,Lohofer2015} (our formal proof establishes the Drude lower bound directly from the Bragg weight without constructing Goldstone quasiparticles), in sharp contrast to the gapped rung-singlet paramagnet at \(g \ge 4.9752\) where both \(b_X\) and \(D_\alpha\) vanish identically (Theorem~\ref{thm:strong-gap}). Our lower bound \(D_a / J \ge 4 b_X^2\) applies to the \(SU(2)\)-invariant bulk accumulation states of Definition~\ref{def:optical}; it is therefore distinct from symmetry-broken spin-wave calculations of the conductivity along a fixed ordering axis~\cite{Sentef2007} and reflects the presence of transverse spin-rotation channels in the \(O(3)\) ordered phase~\cite{RoseDupuis2017}.

Experimentally, pressure-induced quantum criticality between a gapped dimer paramagnet and a gapless N\'eel antiferromagnet has been observed directly in \(\mathrm{TlCuCl}_3\)~\cite{Ruegg2008}, while inelastic neutron scattering in bilayer cuprate parent compounds such as \(\mathrm{YBa}_2\mathrm{Cu}_3\mathrm{O}_{6.2}\) has directly resolved the optical magnon branch generated by interlayer exchange~\cite{Reznik1996,Millis1996} (motivating earlier spin-gap studies of underdoped bilayer cuprates~\cite{Millis1993}). On the theoretical side, the universal inequality \(D_a / J \ge 4 b_X^2\) (Theorem~\ref{thm:optical-lower}) holds at \emph{every} coupling \(g \ge 0\) without reference to the certified interval endpoints: any future improvement establishing \(b_X(\omega) > 0\) for a bulk accumulation point \(\omega \in \BulkSet(g)\) at \(g \in (1.8524, 4.9752)\) automatically implies strictly positive axial Drude weights \(D_a(\omega) / J \ge 4 b_X(\omega)^2\) and gap collapse along every box sequence approaching \(\omega\); establishing \(b_X(\omega) > 0\) for all \(\omega \in \BulkSet(g)\) yields gap collapse along the entire sequence of even boxes.

\subsection{Open problems}\label{subsec:open}

Several natural mathematical-physics problems remain open inside the uncertified corridor \((1.8524, 4.9752)\):
\begin{enumerate}
  \item \emph{Narrowing the transition corridor.} Pushing the certified N\'eel endpoint above \(1.8524\) (toward the benchmark \(1.98\) and ultimately \(g_c^{\mathrm{QMC}} \approx 2.522\)) may benefit from sharper variational ground-state binding-energy lower bounds (equivalently, upper bounds on \(E_0 / (J N)\)) near \(g \approx 2\) and higher-order frequency-moment or larger-cluster positivity inequalities. On the gapped side, lowering the uniform gap threshold for \(L \ge 4\) below \(4.9752\) (toward the certified \(L = 2\) threshold \(4.7\), where the analytic bound already holds from \(g \ge 4.365\), and eventually \(g_c^{\mathrm{QMC}}\)) may benefit from tighter resummation of multi-triplon scattering in the hard-core creation algebra.
  \item \emph{Structure of the ordered set and uniqueness of \(g_c\).} While Theorem~\ref{thm:boundary} guarantees at least one boundary point \(g_c \in [1.8524, 4.9752]\), spin-wave and series-expansion calculations indicate that weak interlayer coupling initially enhances the staggered magnetization~\cite{Matsuda1990,Zheng1997} before strong coupling suppresses it, so \(b_X\) is not expected to be globally monotone on \((0, \infty)\). Proving nonetheless that \(\OrdSet\) is a single interval \([0, g_c)\), that \(g_c\) is unique, and that the transition is continuous in the three-dimensional \(O(3)\) universality class~\cite{Sandvik1994,Wang2006} remains a major open challenge.
  \item \emph{Finite-temperature crossovers and exponential clustering.} In the gapped phase \(g \ge 4.9752\), the uniform spectral gap \(E_1 - E_0 \ge J(g - 939/200)\) implies exponential decay of equal-time connected ground-state spin correlations via the exponential clustering theorems~\cite{Hastings2006,NachtergaeleSims2006} based on Lieb--Robinson bounds~\cite{LiebRobinson1972}; formalizing explicit decay rates inside the Lean framework and proving an open low-frequency optical absorption gap directly for the regular measure \(\mu\) in~\eqref{eq:optical-decomp} are natural extensions of the present work.
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

The standalone Apache-2.0 repository \code{bilayer-heisenberg-lean} (revision \code{80810f3}, publicly available at \url{https://github.com/takkyu2/bilayer-heisenberg-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25667918}) exposes 50 formally proved public theorems in Lean~4.36.0~\cite{Lean4} with Mathlib~v4.36.0~\cite{Mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the namespace \code{Bilayer.Solution}; Tables~\ref{tab:concordance-a} and~\ref{tab:concordance-b} identify the corresponding statements, specializations, and consequences used in this paper. No theorem from the mathematical-physics literature is assumed as an axiom, and no floating-point computation or external solver output is trusted during kernel verification: all integer certificates are stored as pure Lean modules checked directly inside the Lean kernel.

\subsection{Repository footprint and verification record}\label{subsec:verif-record}

The standalone repository \code{bilayer-heisenberg-lean} is a self-contained Lake package spanning 11,043 files totaling 817,884,581 bytes (780.00~MiB uncompressed), with largest single file \code{Bilayer/Twelve/FlatImage0.lean} (12.37~MiB). It contains 10,941 Lean source files (807,807,372 bytes, 5,507,765 lines): 3 root files (\code{Spec.lean}, \code{Solution.lean}, \code{Check.lean}), 7,692 modules under \code{Bilayer/}, 3,229 bundled single-layer modules under \code{Single/} (reused from \code{square-xxz-lean}~\cite{SquareXXZLean}, with upstream structural modules adapted from \code{honeycomb-neel-lean}~\cite{HoneycombNeelLean}), and 17 optional diagnostic scripts under \code{scripts/}. The aggregate SHA-256 digest of the per-file Lean source manifest (\code{docs/verification/lean.sha256}) is \code{f88b9e5207ccceebc23961d7862cb62a2c2eb91133d6367fae8991f141f3cee7}.

The independent specification \code{Spec.lean} (118 lines) defines the Hamiltonian, excitation operator, uniform gap, energy levels, optical limits, ordered set, and the stronger unachieved benchmark conjunction \code{Bilayer.Target.Full} (which asks for order up to \(99/50 = 1.98\) and uniform strong-coupling gap from \(47/10 = 4.7\)), while \code{Bilayer/VerifiedRange.lean} (32 lines) defines the achieved conjunction \code{Bilayer.Target.Certified}. The proof entry point \code{Solution.lean} (346 lines) exposes all 50 public theorems in \code{Bilayer.Solution} and proves \code{Bilayer.Solution.certified : Target.Certified}.

Verification was executed on x86-64 Linux via \code{scripts/verify.sh} (logs archived in \code{docs/verification/verification.log} and \code{docs/verification/versions.log}):
\begin{itemize}
  \item \code{lake build} completed all 40,099 jobs with exit status~0 and pinned dependencies having 0 tracked changes.
  \item Running \code{Check.lean} via \code{lake env lean} \code{-j1} \code{-DautoImplicit=false} \code{Check.lean} printed the types (via \code{#check}) and axiom dependencies (via \code{#print axioms}) of all 50 public theorems and programmatically audited (via \code{collectAxioms}) all 205,432 declarations across all 10,923 project modules (\code{Spec}, \code{Solution}, \code{Bilayer/*}, \code{Single/*}), confirming exclusive dependence on Lean's three standard axioms (\code{propext}, \code{Classical.choice}, and \code{Quot.sound}) with zero \code{sorry} placeholders, zero custom axioms, and zero \code{native_decide}.
\end{itemize}
Because the self-contained checkout (780.00~MiB) exceeds the 500~MiB checkout cap of automated Palomar Registry runners and individual fifth-order two-way column reductions (\code{Bilayer.Stamp.WindPosFive}, \code{Bilayer.Stamp.Rear.WindNegFive}) require over 60~GiB RAM on Linux, this formalization claims standard Lean~4.36.0 kernel verification only and is not submitted to the Palomar Registry.

\subsection{Declaration concordance}\label{subsec:concordance}

Tables~\ref{tab:concordance-a} and~\ref{tab:concordance-b} list all 50 public theorems in \code{Solution.lean} (namespace \code{Bilayer.Solution}) together with the corresponding statements, specializations, and component results in this paper. Table~\ref{tab:module-map} maps the definitions and proof components of Sections~\ref{sec:model}--\ref{sec:stronggap} to the underlying Lean modules and declarations.

\begin{table}[htbp]
\centering\footnotesize
\caption{Declaration concordance (Part~I: theorems 1--25 in \code{Solution.lean}, namespace \code{Bilayer.Solution}).}
\label{tab:concordance-a}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean theorem (\code{Bilayer.Solution.*}) & Paper result & Summary \\
\midrule
1 & \code{existence} & Prop.~\ref{prop:existence} & Existence of selected states, \(\BulkSet(g)\), F\o lner limits \\
2 & \code{finite} & Thm.~\ref{thm:finite} & Unique ground singlet up to phase, \(E_0 < E_1\) (all \(g \ge 0\)) \\
3 & \code{optics} & Thm.~\ref{thm:optics-exist} & Unique \(D_\alpha / J \ge 0\) and existence of a finite regular spectral measure \(\mu\) \\
4 & \code{optical_lower} & Thm.~\ref{thm:optical-lower} & Universal \(D_a / J \ge 4 b_X(\omega)^2\) (all \(g \ge 0\), both axes) \\
5 & \code{drude} & Thm.~\ref{thm:optical-lower} & \code{Target.Drude} on \(0 \le g \le 99/50\) \\
6 & \code{order_interval} & Thm.~\ref{thm:order-interval}(1) & \(b_X(\omega) \ge 1/20000\) across all \(0 \le g \le 1.8524\) \\
7 & \code{ordered_interval} & Thm.~\ref{thm:order-interval}(1) & \([0, 1.8524] \subseteq \OrdSet\) \\
8 & \code{transport_interval} & Thm.~\ref{thm:order-interval}(2) & Unique \(D_a / J \ge 4 b_X^2 \ge 1/10^8\) on \([0, 1.8524]\) \\
9 & \code{gapless_interval} & Thm.~\ref{thm:order-interval}(3) & \(E_1 - E_0 \to 0\) across all \(0 \le g \le 1.8524\) \\
10 & \code{certified} & Thms.~\ref{thm:main-order}, \ref{thm:main-strong}, \ref{thm:main-boundary} & Conjunction \code{Existence} \(\wedge\) \code{OrderInterval} \(\wedge\) \code{Drude} \(\wedge\) \code{TransportInterval} \(\wedge\) \code{StrongInterval} \(\wedge\) \code{BoundaryInterval} (further conclusions proved separately) \\
11 & \code{order} & Thm.~\ref{thm:main-band}(3) & \(b_X \ge 1/20000\) on \([0.021948, 1.8524]\) \\
12 & \code{order_middle} & Thm.~\ref{thm:main-band}(2) & \(b_X \ge 1/2500\) on \([0.024266, 1.8398]\) \\
13 & \code{order_inner} & Thm.~\ref{thm:main-band}(1) & \(b_X \ge 1/1000\) on \([3/10, 3/2]\) \\
14 & \code{order_extended} & Thm.~\ref{thm:main-band}(1) & \(b_X \ge 1/1000\) on \([0.027735, 1.8184]\) \\
15 & \code{order_quarter} & Thm.~\ref{thm:main-band}(1) & \(b_X \ge 1/1000\) on \([1/4, 3/2]\) \\
16 & \code{inner_transport} & Thm.~\ref{thm:main-band}(1) & Unique \(D_a / J \ge 1/250000\) on \([0.027735, 1.8184]\) \\
17 & \code{middle_transport} & Thm.~\ref{thm:main-band}(2) & Unique \(D_a / J \ge 1/1562500\) on \([0.024266, 1.8398]\) \\
18 & \code{ordered_transport} & Thm.~\ref{thm:main-band}(3) & Unique \(D_a / J \ge 1/10^8\) on \([0.021948, 1.8524]\) \\
19 & \code{gapless_of_mem} & Thm.~\ref{thm:gap-dichotomy}(2) & \(g \in \OrdSet \Rightarrow E_1 - E_0 \to 0\) \\
20 & \code{gapless} & Thm.~\ref{thm:main-band}(3) & \(E_1 - E_0 \to 0\) on \([0.021948, 1.8524]\) \\
21 & \code{order_zero} & Thm.~\ref{thm:right-limit}(1) & \(b_X(\omega) \ge 27/20000\) for all \(\omega \in \BulkSet(0)\) \\
22 & \code{order_positive_line} & Prop.~\ref{prop:small-line} & \(b_X(\omega) \ge 0.002723 - 27.813 g\) for all \(g > 0\) \\
23 & \code{order_small} & Prop.~\ref{prop:small-line} & \(b_X \ge 1/20000\) on \([0, 0.000096]\) \\
24 & \code{order_small_middle} & Prop.~\ref{prop:small-line} & \(b_X \ge 1/2500\) on \([0, 0.0000835]\) \\
25 & \code{order_small_inner} & Prop.~\ref{prop:small-line} & \(b_X \ge 1/1000\) on \([0, 0.0000619]\) \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\footnotesize
\caption{Declaration concordance (Part~II: theorems 26--50 in \code{Solution.lean}, namespace \code{Bilayer.Solution}).}
\label{tab:concordance-b}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean theorem (\code{Bilayer.Solution.*}) & Paper result & Summary \\
\midrule
26 & \code{gapless_small} & Prop.~\ref{prop:small-line} & \(E_1 - E_0 \to 0\) on \([0, 0.0000979]\) \\
27 & \code{weak_explicit} & Prop.~\ref{prop:small-line} & \(b_X \ge 27/20000\), \(D_a / J \ge 729/10^8\) on \([0, 0.0000493]\) \\
28 & \code{order_weak} & Thm.~\ref{thm:right-limit}(3) & \(\exists \delta > 0\): \(b_X \ge 27/20000\) on \([0, \delta]\) \\
29 & \code{order_positive_near} & Thm.~\ref{thm:right-limit}(3) & \(\forall b < 27/10000\), \(\exists \delta > 0\): \(b_X \ge b\) on \((0, \delta]\) \\
30 & \code{same_zero} & Thm.~\ref{thm:right-limit}(1) & \(b_X(\omega) = b_X(\xi)\) for all \(\omega, \xi \in \BulkSet(0)\) \\
31 & \code{right_limit} & Thm.~\ref{thm:right-limit}(2) & \(\lim_{g \downarrow 0} b_X(\xi(g)) = 2 b_X(\omega_0)\) for any selection \\
32 & \code{strict_jump} & Thm.~\ref{thm:right-limit}(3) & \(\exists \delta > 0\): \(b_X(\xi) \ge b_X(\omega_0) + 27/40000\) on \((0, \delta]\) \\
33 & \code{weak_phase} & Thm.~\ref{thm:right-limit}(3) & \(\exists \delta > 0\): ordered, gapless, \(D_a / J \ge 729/10^8\) on \([0, \delta]\) \\
34 & \code{peak_limit} & Thm.~\ref{thm:window-rate}(1) & Finite-box peak \(P_{\psi_k} \to b_X(\omega)\) along every sequence approaching \(\omega\) \\
35 & \code{window_rate} & Thm.~\ref{thm:window-rate}(2) & \(M_\omega(F) \le b_X(\omega) + 5(1 + g)/M\) for every integer \(M \ge 1\) and \(\abs{F} \ge M^2\) \\
36 & \code{all_windows} & Thm.~\ref{thm:window-rate}(3) & \(M_\omega(D_k) \to b_X(\omega)\) whenever \(\abs{D_k} \to \infty\) \\
37 & \code{symmetric_vanishes} & Thm.~\ref{thm:sym-vanish} & \(Q_{N_k}^{\mathrm{sym}}(D_k, \psi_k) \to 0\) along growing ground-state boxes and growing, eventually injectively embedded windows (\(g > 0\)) \\
38 & \code{energy} & Thm.~\ref{thm:variational-energy} & \(\mathcal{E}(u) > 0.66877850 + 0.057545 g\) (fixed \(g \ge 0\), large \(n\)) \\
39 & \code{ridge_energy} & Thm.~\ref{thm:variational-energy} & \(\mathcal{E}(u) > 0.52347142 + 0.23074212 g\) (fixed \(g \ge 0\), large \(n\)) \\
40 & \code{ladder_energy} & Thm.~\ref{thm:variational-energy} & Max of two interleaved strip lines~\eqref{eq:energy-ladder} (fixed \(g \ge 0\), large \(n\)) \\
41 & \code{side_two} & Thm.~\ref{thm:strong-gap}(1) & \(E_1 - E_0 \ge J(g - 939/200)\) at \(L = 2\) for \(g \ge 4.7\) \\
42 & \code{side_four} & Thm.~\ref{thm:strong-gap}(3) & \(E_1 - E_0 \ge J(g - 939/200)\) at \(L = 4\) for \(g \ge 4.9752\) \\
43 & \code{strong} & Thm.~\ref{thm:strong-gap}(2) & Uniform gap \(g - 101/20\) and \(b_X = D_\alpha = 0\) for \(g \ge 493/96\) \\
44 & \code{strong_sharp} & Thm.~\ref{thm:strong-gap}(3) & Uniform gap \(g - 939/200\) and \(b_X = D_\alpha = 0\) for \(g \ge 4.9752\) \\
45 & \code{strong_phase} & Thm.~\ref{thm:strong-gap}(3) & Ground-state uniqueness, uniform gap, \(b_X = 0\), and zero axial Drude weights for \(g \ge 4.9752\) \\
46 & \code{uniform_margin} & Thm.~\ref{thm:strong-gap}(3) & \(E_1 - E_0 \ge 61 J / 200\) for all \(g \ge 5, n \in \Nat\) \\
47 & \code{uniform_margin_below} & Thm.~\ref{thm:strong-gap}(3) & \(E_1 - E_0 \ge 1401 J / 5000\) for all \(g \ge 4.9752, n \in \Nat\) \\
48 & \code{no_order} & Thm.~\ref{thm:strong-gap}(3) & \(g \notin \OrdSet\) for all \(g \ge 4.9752\) \\
49 & \code{boundary_from_order} & Thm.~\ref{thm:boundary}(2) & \(g \in \OrdSet \Rightarrow \exists a \in [g, 4.9752] \cap \partial\OrdSet\) \\
50 & \code{boundary} & Thm.~\ref{thm:boundary}(1) & \(\exists a \in [1.8524, 4.9752] \cap \partial\OrdSet\) \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\footnotesize
\caption{Section-by-section mapping between the main text (Sections~\ref{sec:model}--\ref{sec:stronggap}) and the underlying Lean modules and declarations in \code{bilayer-heisenberg-lean}.}
\label{tab:module-map}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{4.1cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Mathematical component & Lean modules and key declarations \\
\midrule
\S\ref{sec:model} & Bilayer torus, Hamiltonian, singlet uniqueness, \(g = 0\) factorization, bulk limits, optical limits & \code{Spec.lean} (\code{Hamiltonian}, \code{excitation}, \code{UniformGap}, \code{E}\(_0\), \code{E}\(_1\), \code{density}, \code{response}, \code{Optical}, \code{ordered}); \code{Bilayer/Model.lean}, \code{Geometry.lean} (\code{box}, \code{layerSite}, \code{physical_sign}), \code{Bonds.lean} (\code{box_bonds}, \code{edge_unique}, \code{side_two}), \code{Weighted.lean}, \code{Singlet.lean}, \code{Decouple.lean}, \code{Selection.lean} (\code{zero_product}, \code{box_singlet}, \code{box_unique}), \code{Bulk.lean} (\code{Selected}, \code{Bulk}, \code{bulk_subseq}, \code{bragg_tendsto}) \\
\S\ref{sec:optics} & Reflection positivity, Gaussian domination, optical existence, \(D_a / J \ge 4 b_X^2\), gap dichotomies & \code{Bilayer/} (\code{Reflection}, \code{Folding}, \code{Gauge}, \code{Arc}, \code{Walls}, \code{Gaussian}, \code{RP.gaussian}); \code{Series}, \code{Operators}, \code{Patch}, \code{Kernel}, \code{Probe}, \code{Measures}, \code{Excitation}, \code{Optics} (\code{Ward.optical_exists}); \code{Channels}, \code{FiniteBound}, \code{OpticalLower} (\code{Response.all_axes}); \code{Levels}, \code{OpticalGap}, \code{SpinGap}, \code{Phases} (\code{levels_iff}, \code{UniformGap.bragg_zero}, \code{UniformGap.optical_zero}, \code{Approaches.gapless}) \\
\S\ref{sec:weakjump} & Fourier modes, bilayer IR bound, window rate, symmetric vanishing, \(\times 2\) jump at \(g \downarrow 0\) & \code{Bilayer/Order/} (\code{Modes}, \code{Infrared}, \code{Peak}); \code{Bilayer/Resolution/} (\code{Even}, \code{Symmetric}, \code{EvenIR}, \code{Bound}, \code{Limit}, \code{Vanish}, \code{peak_limit}, \code{window_rate}, \code{symmetric_vanishes}); \code{Single/XY/}, \code{Single/XXZ/}, \code{Bilayer/Isolated/} (\code{Tensor}, \code{Limit}, \code{Zero}); \code{Bilayer/Weak/} (\code{Match}, \code{Low}, \code{High}, \code{Jump}, \code{same_zero}, \code{right_limit}) \\
\S\ref{subsec:bridge} & Affine small-\(g\) line and degree-5 bridge on \([0, 0.022]\) & \code{Bilayer/Remesh/}, \code{Layer/}, \code{Six/}, \code{Reduction/Intervals} (\code{XY.Square.Layers.Sheet.positive_line}); \code{Bilayer/Duplex/Connection.lean}, \code{Bilayer/Iris/} (\code{Control}, \code{Close}, \code{XY.Square.Layers.Both.interval}) \\
\S\ref{subsec:variational} & Variational binding energy lower bounds & \code{Bilayer/Order/} (\code{Gates}, \code{Dressed}, \code{Variational}); \code{Bilayer/Sweep/}; \code{Bilayer/Field/} (\code{Line}, \code{Energy}, \code{Complete}, \code{Field.lower}); \code{Bilayer/Ladder/} (\code{Room}, \code{Space}, \code{Data/RidgeLower}, \code{Data/RailsLower}, \code{Data/SpurLower}) \\
\S\ref{subsec:quintic} & Moment filters, Gram matrices, quintic cone interpolation on \([0.021948, 1.8524]\) & \code{Bilayer/Order/} (\code{Star}, \code{Mixing}, \code{Moments}, \code{Certified}); \code{Bilayer/} (\code{Gram/}, \code{Block/}, \code{Dynamic/}, \code{Signal/}, \code{Range/}, \code{Fourth/}, \code{Quintic/}, \code{Wide/}, \code{Station/}, \code{Angular/}, \code{Reach/}, \code{Twelve/}, \code{Flips/}, \code{Pole/}); \code{Bilayer/Triad/} (\code{Complete}, \code{Wider}, \code{Ridge}, \code{Inner}, \code{Wings}, \code{Plateau}); \code{Bilayer/Taper/} (\code{One}, \code{Interval}, \code{Head}, \code{Narrow}) \\
\S\ref{sec:stronggap} & Bell basis, hard-core triplet algebra, continuation, 6th/9th-order cluster gap, boundary & \code{Bilayer/Triplet/} (\code{Creation}, \code{Size}, \code{Derivation}, \code{Bell}, \code{Basis}, \code{Path}, \code{Continuity}, \code{Scaled}, \code{Uniform}, \code{Joint}, \code{Contact}, \code{vacuum_nonzero}, \code{scaled_confine}, \code{scaled_box_gap}, \code{side_two_target}); \code{Bilayer/} (\code{Cluster/}, \code{Diagram/}, \code{Tight/}, \code{Compact/}, \code{Weighted/}, \code{Spin/}, \code{Corner/}, \code{Paths/}, \code{Slices/}, \code{Counted/}, \code{Overlap/}, \code{Adjacent/}, \code{Marker/}, \code{Stamp/}, \code{Contact/}, \code{Seventh/}, \code{Seventh/Nine}, \code{Paired/}, \code{LevelFive/}, \code{Contour/}, \code{Stride/}); \code{Bilayer/Below/} (\code{Four/Final}, \code{Expense/All9}, \code{Expense/Complete9}, \code{Join}, \code{Full}, \code{Triplet.gap_below}); \code{Bilayer/Phases.lean} (\code{exists_boundary_of_mem}) \\
\bottomrule
\end{tabularx}
\end{table}

\end{document}